\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1in,vmargin=0.98in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Poisson statistics and exceptional scales for prime multiples},pdfauthor={Zhongpai Gao}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\TT}{\mathbb T}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\SSS}{\mathfrak S}
\newcommand{\cent}[1]{\langle #1\rangle}
\allowdisplaybreaks[2]
\newcommand{\Pc}{\mathcal P}
\newcommand{\Rk}{\mathcal R}
\newcommand{\cm}{\mathcal A}
\newcommand{\Tg}{\mathcal T}
\newcommand{\vol}{\operatorname{vol}}
\title{\vspace{-1.6em}Poisson statistics and exceptional scales for prime multiples}
\author{Zhongpai Gao}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Mark the first $N$ prime multiples of $\alpha$ on the unit circle.
How many neighbors does a point have within one mean spacing?
For uniform $\alpha$, the average count converges in probability
to two, yet its variance tends to a positive constant. Whenever
$T\to\infty$ and $T=o(N)$, the probability that the average
exceeds $T$ is asymptotic to $6.47865\ldots/(T^2\log N)$.
This holds even if $T$ grows more slowly than any power of $\log N$.
We identify the rational approximations responsible for these
rare clusters and give the corresponding law for groups of any
fixed size.

For almost every multiplier, consecutive gaps have the Poisson
limit along sample sizes of logarithmic density one, even for
all runs containing a fixed positive fraction of the primes.
For a fixed badly approximable multiplier, including the golden
ratio, we prove that the average number of neighbors within $s$
mean spacings has limit inferior at least $1.1303s-1/2$.
The number of points in a randomly placed interval of length
$T/N$ has variance with limit inferior at least $T/2$ for fixed $T>0$.
We construct a single table of pair weights that passes the
second-moment tests below yet gives a count proportional to $s^2$ for small $s$. The predicted pair limit $2s$ remains open.
\end{abstract}

\section{How often do prime multiples cluster?}

Wrap the real line around a
circle of circumference one and mark the points
\[
         2\alpha,\quad 3\alpha,\quad 5\alpha,\quad
         7\alpha,\quad \ldots,\quad Q\alpha\pmod 1.
\]
Here $Q$ is the $N$th prime. The mean gap is $1/N$. Count the neighbors within $s/N$ of each
point, in either direction, and average over the $N$ starting
points. With $\Pc$ the set of primes up to $Q$ this gives
\[
 R_2(s;\alpha)=\frac1N\#\{p,p'\in\Pc:p\ne p',\
                  \|(p-p')\alpha\|_{\TT}\le s/N\},
\]
where $\TT=\RR/\ZZ$ and $\|\cdot\|_{\TT}$ is distance to the
nearest integer. For uniform $\alpha$ on $\TT$ the mean is
$2s(1-1/N)$ when $N>2s$, just as for independent uniform points.

The mean hides a striking effect. Take $\alpha=1/5$.
Apart from $5\alpha$, all the points occupy just four positions.
If $|\alpha-1/5|\le s/(NQ)$, points from the same residue class
modulo five still lie within $s/N$ of each other. Similar clusters
form near every fraction with a sufficiently small denominator.
Though these neighborhoods occupy little of the circle, they
account for the entire limiting variance.

\paragraph{The size of a rare event.}
For fixed $s>0$ and every $T\to\infty$ with $T/N\to0$ we prove
\begin{equation}\label{pairtail}
  \PP_\alpha\{R_2(s;\alpha)>T\}
  \sim \frac{10s}{3T^2\log N}
         \prod_{p\ \mathrm{prime}}\left(1+\frac1{p(p-1)}\right).
\end{equation}
At $s=1$ this gives about $6.48/(\log N)^3$ for more than $\log N$
neighbors on average, and $6.48/(N\log N)$ for more than $\sqrt N$.
Theorem~\ref{tail} counts groups of any fixed size. Its proof uses
Sections~\ref{sec:exception}--\ref{sec:tail} and is independent of
the proof of concentration.

\paragraph{What happens as the sample grows?}
Walker \cite[Theorem 3]{Walker} showed that for almost every
fixed $\alpha$ the pair counts cannot approach $2s$ for every
$s>0$ along the full sequence of sample sizes. We ask how this
failure can coexist with the behavior of a typical sample.
At any given large $N$, only a small proportion of multipliers
give an appreciable error. As $N$ varies, the exceptional sets
move. Almost every multiplier enters them repeatedly, sometimes
for a whole range of consecutive sample sizes.

\subsection{Typical counts and their moments}

To count groups of $k$ points, start at one prime and choose
$k-1$ distinct neighbors in order. We record both the positions
of the neighbors relative to the starting point and the sizes of
the primes. The latter are called \emph{marks}. For $k\ge2$ and a
bounded box $F\subset[0,1]^k\times\RR^{k-1}$ define
\begin{equation}\label{stat}
 \Rk_k(F;\alpha)=\frac1N
 \sum_{p_1,\ldots,p_k\in\Pc}^{\ne}
 \ind_F\left((p_i/Q)_{i=1}^k,
      (N\cent{(p_i-p_1)\alpha})_{i=2}^k\right).
\end{equation}
Here $p_i$ inside a tuple denotes the prime in position $i$,
$\ne$ requires all entries to be distinct, and
$\cent{x}\in[-1/2,1/2)$ represents $x$ modulo one.
We use $|F|$ for volume and $|\cdot|$ also for Lebesgue
probability on $\TT$. For $F=[0,1]^k\times[-s,s]^{k-1}$ we write
$R_k(s;\alpha)$, or $R_{k,N}$ when several sample sizes occur.
The Poisson prediction is $(2s)^{k-1}$.

\begin{theorem}[Concentration]\label{concentration}
For every fixed $k\ge2$ there exists $c_k>0$ such that for
each bounded box $F$ and each $\eps>0$,
\begin{equation}\label{conc}
   |\{\alpha:|\Rk_k(F;\alpha)-|F||>\eps\}|
             \ll_{k,F,\eps}(\log N)^{-c_k}.
\end{equation}
\end{theorem}

To see how a large cluster forms, move a distance $t/(NQ)$
from a reduced fraction $a/q$. Two primes in the same residue
class then have scaled separation $|t|\,|p-p'|/Q$ for bounded
$t$ and large $N$. The following volume describes the fraction
of such groups that stay close.
For $t\in\RR$ let
\[
  V_{k,s}(t)=\int_0^1
      \left|\{y\in[0,1]:|t(y-x)|\le s\}\right|^{k-1}dx,
  \qquad
  C_\varphi=\prod_p\left(1+\frac1{p(p-1)}\right).
\]
Thus $V_{k,s}(t)$ is the probability that each of $k-1$
independent uniform points is within $s/|t|$ of a further
uniform point in the interval. It equals one for $|t|\le s$
and is $O_{k,s}(|t|^{1-k})$ as $|t|\to\infty$.

\begin{theorem}[Moment threshold and limiting constants]\label{mom}
Let $s>0$, $r>0$ and $k\ge2$ be fixed. Put $b=r(k-1)$,
$E_N(\alpha)=|R_k(s;\alpha)-(2s)^{k-1}|$ and, for $b\ge2$,
$I_{k,r}(s)=\int_\RR V_{k,s}(t)^r\,dt$. Then
\begin{equation}\label{momd}
 \int_{\TT} E_N(\alpha)^r\,d\alpha
 \begin{cases}
       =o(1) & b<2,\\[2pt]
       \longrightarrow C_\varphi I_{k,r}(s) & b=2,\\[2pt]
       \displaystyle\sim \frac{N^{b-1}}{Q} I_{k,r}(s)
                \sum_{q\ge1}\frac1{\varphi(q)^{b-1}} & b>2 .
 \end{cases}
\end{equation}
For every fixed $\eps>0$, the measure of $\{E_N>\eps\}$
is at least $c_{s,k,\eps}/\log N$ for large $N$, with
$c_{s,k,\eps}>0$.
\end{theorem}

For pairs $V_{2,s}(t)=2s/|t|-(s/t)^2$ when $|t|>s$.
Putting $u=s/|t|$ on the two tails gives
\[
 I_{2,2}(s)=2s\left(1+\int_0^1(2-u)^2\,du\right)=20s/3 .
\]
For triples, with
$u=s/|t|\le1$, the defining integral gives
\[
 V_{3,s}(t)=
 \begin{cases}
      4u^2-10u^3/3 & 0\le u\le 1/2,\\
      2u-1/3-2u^3/3 & 1/2<u\le 1 .
 \end{cases}
\]
Thus $I_{3,1}(s)=4s(1+\log2)$. The pair mean differs from $2s$
by $2s/N$. The negative part of $R_3-(2s)^2$ is bounded and
tends to zero in probability, so its mean tends to zero. Hence
\[
  \operatorname{Var}_\alpha R_2(s;\alpha)\longrightarrow
      \frac{20s}3 C_\varphi,\qquad
  \EE_\alpha R_3(s;\alpha)\longrightarrow (2s)^2+4s(1+\log2)C_\varphi .
\]

Each logarithmic range of denominators contributes to the
critical moment. More precisely, if $b=2$, $0\le u<v<1$ and
$T>0$ is fixed, the integral of $E_N^r$ over the arcs
\[
    \alpha=a/q+t/(NQ),\qquad (a,q)=1,\quad
    N^u\le q\le N^v,\quad |t|\le T
\]
tends to $(v-u) C_\varphi\int_{-T}^T V_{k,s}(t)^r\,dt$.
We prove this along with Theorem~\ref{mom}.

\subsection{Following one multiplier}

A set of sample sizes has logarithmic density one if the sum
of $1/N$ over its members up to $X$ is asymptotic to $\log X$.
This gives comparable weight to each doubling of the sample size.
A single set will work for all the local tests.

\begin{corollary}[Almost every multiplier]\label{density}
For almost every $\alpha$ there is a set $\mathcal N_\alpha$
of integers $N\ge3$ with
\[
         \sum_{\substack{N\ge3\\N\notin\mathcal N_\alpha}}
                  \frac{1}{N\log N}<\infty
\]
such that all the correlations \eqref{stat} tend to $|F|$
as $N\to\infty$ in $\mathcal N_\alpha$. In particular
$\mathcal N_\alpha$ has logarithmic density one. Along it,
the local process at a random point of the circle is Poisson
with unit intensity. From a uniformly chosen prime multiple,
any fixed number of consecutive clockwise gaps multiplied by
$N$ converge jointly to independent mean-one exponentials.
The marks $p/Q$ converge to independent uniforms, independent
of the gaps. These local and gap laws also hold in probability
over $\alpha$ along the full sequence.
\end{corollary}

We next ask how often an entire block of sample sizes is
exceptional. Fix $k\ge2$ and $s>0$.

\begin{theorem}[Exceptional scales]\label{peaks}
Let $\mathcal J$ be any fixed set of positive integers and
$T_j\ge T_0(k,s)$ any fixed thresholds for $j\in\mathcal J$.
For almost every $\alpha$ the following statements hold.
\begin{itemize}
\item If $\sum_{j\in\mathcal J}1/(jT_j^2)<\infty$, then for
all sufficiently large $j\in\mathcal J$,
\[
    \max_{2^j\le N<2^{j+1}} R_{k,N}(s;\alpha)\le T_j^{k-1}.
\]
\item If the sum diverges, then for infinitely many
$j\in\mathcal J$,
\[
    \min_{2^j\le N<2^{j+1}} R_{k,N}(s;\alpha)>T_j^{k-1}.
\]
\end{itemize}
In particular, for almost every $\alpha$ and all $k\ge2$, $s>0$,
\begin{equation}\label{exponent}
   \limsup_{N\to\infty}
      \frac{\log(1+R_{k,N}(s;\alpha))}{\log\log\log N}
                 =\frac{k-1}{2}.
\end{equation}
\end{theorem}

This theorem also clarifies the density assertion of
Corollary~\ref{density}. For almost every multiplier any
subsequence with bounded pair statistic at a fixed $s>0$
has lower natural density zero. In other words, along some
arbitrarily large cutoffs $X$ the proportion of the first $X$
integers that it contains tends to zero. Even a set of indices chosen
after seeing $\alpha$ cannot have natural density one and
give convergence. For a fixed deterministic subsequence
meeting the dyadic blocks in $\mathcal J$ with
$\sum_{j\in\mathcal J}1/j=\infty$, the statistic is unbounded
for almost every multiplier. In this last assertion the null
set may depend on the chosen subsequence. The proof also gives
arbitrarily long ranges of sample sizes on which almost all
normalized gaps are small.

\subsection{The probability of a large cluster}

We now return to a single sample size. The constant in the next
formula is half the critical moment constant in
Theorem~\ref{mom}. All logarithms are natural.

\begin{theorem}[Large deviations]\label{tail}
Fix $k\ge2$ and $s>0$. For every sequence of real thresholds
$T=T(N)$ with $T\to\infty$ and $T/N\to0$,
\begin{equation}\label{tailformula}
 \PP_\alpha\{R_k(s;\alpha)>T^{k-1}\}
     \sim \frac{C_\varphi}{2T^2\log N}
                     \int_{\RR} V_{k,s}(t)^{2/(k-1)}\,dt .
\end{equation}
The same asymptotic formula holds for $\PP_\alpha\{E_N>T^{k-1}\}$.
\end{theorem}

For pairs the integral is $20s/3$, giving \eqref{pairtail}.
For triples it is $4s(1+\log 2)$, as calculated above.
The factor $T^{-2}$ has a geometric origin. The important
denominators have size comparable to $N/T$. Up to this size
there are about $(N/T)^2$ reduced fractions on the circle. The
natural width of an interval around each is $1/(NQ)$. The proof determines
the constant by finding how much of each interval qualifies.
Two averages allow $T$ to grow arbitrarily slowly. A moment
bound replaces a worst-case estimate for primes in one residue class.
An integrated sieve bound discards multipliers with two independent
short lattice vectors. At a fixed threshold
the concentration estimate and the lower bound in
Theorem~\ref{mom} still leave a gap.

\subsection{Related work and plan of the proof}

Rudnick and Sarnak \cite{RS} studied pair correlations by
averaging over a multiplier. Bloom, Chow, Gafni and Walker
\cite{BCGW} related the question to the number of ways to
represent an integer as a difference of two terms. Walker's
result for primes \cite{Walker} motivates the distinction
between convergence in probability and convergence for a
single multiplier along all sample sizes.

Hauke \cite[Theorem 1 and p.~4]{Hauke} proves Poisson statistics
for multiples of a badly approximable number taken along
certain sequences of integers with no small prime factors.
He conjectures that for every badly approximable $\alpha$ the
prime multiples themselves have Poisson correlations of all
orders along the full sequence. Here badly approximable means
$\inf_{n\ge1} n\|n\alpha\|_{\TT}>0$. The badly approximable numbers
have measure zero. Theorem~\ref{bad} gives a separate bound for
each of them. Proposition~\ref{target} measures the remaining
error for pairs. Theorem~\ref{explicit} gives a positive lower bound
at half the mean spacing. Theorem~\ref{windowvar} concerns a different
source of randomness. We keep the multiplier fixed and slide a
window around the circle. Its count retains at least half the
Poisson variance in the limit inferior.

Two related papers treat other aspects of this question. The
occupancy result in \cite{Occupancy} gives a positive proportion of
windows with any prescribed count, even for very small fixed
windows. Its lower bound for two points deteriorates rapidly as the
window shrinks. The full-dimension result in \cite{Dimension} gives
all orders of correlation for a large set of multipliers, without
deciding the golden ratio. Here we ask how far second moments
alone can take us for a specified multiplier. Theorem~\ref{common}
shows why the tests below leave room for far fewer close pairs
than the Poisson prediction.

Erd\H os asked whether prime multiples could be uniformly
distributed over long runs with unrestricted starting index.
Alexeev, Putterman, Sawhney, Sellke and Valiant
\cite[Theorem 4.1]{APSSV} answered this in the negative for
every multiplier. We restrict the start by requiring a run of
at least $\delta N$ among the first $N$ primes. Within each such
run we observe distances on the scale of its own mean gap.
Theorems~\ref{runs} and~\ref{growth} describe both the quietest
and the most crowded runs.

A different choice of origin leads to fractions with prime
denominators. Xiong and Zaharescu \cite{XZ} studied pairs of
these fractions. A companion paper \cite{Comp} treats higher
correlations and counts prime multiples near zero. Here the
origin is itself a prime multiple. To compute a second moment
we choose two starting primes independently. Keeping both
variables makes the linear forms distinct even when the two
lists of displacements agree.

\paragraph{Reading guide.}
Sections~\ref{sec:coords}--\ref{sec:conc} prove concentration.
We partition the circle between consecutive reduced fractions of
bounded denominator and temporarily discard intervals with a
small endpoint denominator. On the remaining intervals each
neighbor is described by two small integers. This lets us use
estimates of Leng \cite{Leng} and Tao and Ter\"av\"ainen \cite{TT}
to count simultaneous prime values.
Section~\ref{sec:exception} explains why the discarded intervals
matter for moments and computes the shape of a cluster near a
rational number. Section~\ref{sec:blocks} proves the recurrence
test using a sieve and the Duffin--Schaeffer theorem \cite{KM}.
Section~\ref{sec:tail} computes the probability in
Theorem~\ref{tail}. Section~\ref{sec:gaps} passes from counts
to consecutive gaps. Sections~\ref{sec:windows} and~\ref{sec:gold}
can be read separately using the preceding results.

\section{Two coordinates for each neighbor}\label{sec:coords}

A small gap means that $(p_i-p_1)\alpha$ is close to an integer.
Instead of searching through all possible prime differences,
we first find two fractions bracketing $\alpha$. Their numerators
and denominators give a basis in which a small gap needs only
two small integer coordinates.

Set
\[
     H=\sqrt{Q/N}\asymp\sqrt{\log Q},\qquad
     W=\sqrt{QN}=Q/H,\qquad M=\lfloor W\rfloor.
\]
Partition $[0,1]$ by consecutive reduced fractions $a/q<b/r$
of Farey order $M$. The ordered endpoint denominators run once
over the pairs
\[
              1\le q,r\le M,\qquad q+r>M,\qquad (q,r)=1,
\]
and $qb-ra=1$. For completeness, each such pair gives unique
endpoints by solving $ra=-1\bmod q$ with $0\le a<q$. A fraction
strictly between them has denominator at least $q+r$, by writing
its column in this basis. Conversely, for every left endpoint
$a/q<1$ take the unique $M-q<r\le M$ in the required class.
This gives its successor. Endpoints themselves form a null set.

Write
\begin{equation}\label{chart}
 \alpha=a/q+t/(qr),\quad 0<t<1,\qquad
 x=q/W,\quad y=r/W,\qquad d\alpha=\frac{dt}{W^2 xy}.
\end{equation}
For $0<\delta<1/4$, let $\cm_\delta$ be the union of the intervals
with $\min(x,y)\ge\delta$. The omitted measure is $O(\delta)$.
Indeed for $q<\delta W$ there are at most $q$ choices of $r$,
each $\gg W$, and the interval lengths are $1/(qr)$. Interchange
$q,r$ for the other end.

Given an anchor prime $p_1$ and a neighbor $p_i$, let
$n$ be the nearest integer to $(p_i-p_1)\alpha$. Write
\[
      (p_i-p_1,n)=u(q,a)+v(r,b),\qquad (u,v)\in\ZZ^2 .
\]
The coordinates are unique. They give
\begin{equation}\label{move}
 \begin{pmatrix}(p_i-p_1)/Q\\ N((p_i-p_1)\alpha-n)\end{pmatrix}
 =\begin{pmatrix}x&y\\ t/y&-(1-t)/x\end{pmatrix}
        \begin{pmatrix}u/H\\v/H\end{pmatrix}.
\end{equation}
The determinant of the matrix is $-1$ and the inverse has entries
$O(1/\delta)$ on $\cm_\delta$. Thus every relevant offset
$z=(u,v)$ satisfies $|z|_\infty\le C_F H/\delta$.
Conversely, bounded displacement on the left forces the integer
$n$ to be the nearest one for large $N$. Different offsets producing
the same prime would give different integers within $O_F(1/N)$
of the same number. This is impossible. In particular, within one
tuple we need only enforce distinct offsets, including zero.

For the first and second moments take $l=1,2$ copies, respectively.
Write $J=lk$, $n_0=2l(k-1)$, and let
$z_{\nu1}=0$, $z_{\nu i}=(u_{\nu i},v_{\nu i})$ for
$1\le\nu\le l$, $2\le i\le k$. A star requires offsets to be
distinct within each copy only. With $a_\nu$ the prime starting
the $\nu$th copy, the primality conditions are on the $J$ forms
\begin{equation}\label{forms}
             L_{\nu i}=a_\nu+u_{\nu i}q+v_{\nu i}r .
\end{equation}
They are pairwise nonproportional. Within one copy this follows
from the coefficient one and distinct offsets. Across two copies
it follows from the two different anchor variables. In particular,
the same primes may occur in the two tuples. There is no separate
diagonal removal in this second moment.

\section{The prime count and its local factors}

For each prime $p$ take the uniform probability on
$(q,r,a_1,\ldots,a_l)\in\FF_p^{l+2}$ and set
\begin{equation}\label{beta}
 \beta_p(\mathbf z)=(1-1/p)^{-J}
   \PP\big((q,r)\ne(0,0),\ L_{\nu i}\ne0\ \forall \nu,i\big),
          \qquad \SSS(\mathbf z)=\prod_p\beta_p(\mathbf z).
\end{equation}
For a starred list define the positive integer
\[
 D(\mathbf z)=\prod_{\nu}\prod_{i<j}
         \gcd(|u_{\nu i}-u_{\nu j}|,|v_{\nu i}-v_{\nu j}|).
\]
If $p\nmid D(\mathbf z)$, the zero sets of the forms are distinct
hyperplanes. Each has density $1/p$ and any two meet in density
$1/p^2$. The pair of zero coordinates for $q,r$ costs at most
$1/p^2$. Two inclusion-exclusion bounds give
\begin{equation}\label{excep}
           |\beta_p-1|\ll_k p^{-2}+\ind_{p\mid D(\mathbf z)}p^{-1}.
\end{equation}
The product converges, allowing a zero at a finite prime.
For arbitrary lists with coincidences $|\beta_p-1|\ll_k 1/p$
still holds.

\subsection{A uniform linear count}

\begin{lemma}\label{count}
Suppose the offsets are starred and bounded by $(\log Q)^2$.
Let $\mathcal B$ be a box in $(0,W]^2\times(0,Q]^l$.
Write $\mathcal D$ for its intersection with $0<L_{\nu i}\le Q$
for all entries. Uniformly over these data,
\begin{equation}\label{lin}
 \sum_{\substack{(q,r,\mathbf a)\in\mathcal D\cap\ZZ^{l+2}\\(q,r)=1}}
       \prod_{\nu,i}\ind_{\Pc}(L_{\nu i})
 =\frac{1}{(\log Q)^J}
       \left(\SSS(\mathbf z)\vol(\mathcal D)
                    +O_k(W^2 Q^l H^{-1})\right).
\end{equation}
\end{lemma}

\begin{proof}
We give the details of the uniformity in the growing coefficients.
Let $w=\exp((\log Q)^{1/10})$ and
$\Lambda_w(n)=\prod_{p<w}((1-1/p)^{-1}\ind_{p\nmid n})$.
For every fixed $d\ge2$ and $A>0$ we use
\begin{equation}\label{input}
     \|\Lambda-\Lambda_w\|_{U^d[Q]}\ll_{d,A}(\log Q)^{-A}.
\end{equation}
Here $\Lambda$ is the von Mangoldt function and the interval
norm is divided by the norm of the interval indicator.
Leng \cite[Theorem 7]{Leng} gives a saving of
$\exp(-(\log Q)^{c_d})$ against the Siegel model.
Tao and Ter\"av\"ainen \cite[Theorem 2.5]{TT} bound the norm of
the correction by $O_d(q_0^{-c'_d})$ in the presence of an
exceptional character of conductor $q_0$ and a real zero
$1-\beta\ll1/\log w$. Siegel's lower bound
$1-\beta\gg_\nu q_0^{-\nu}$ for every $\nu>0$ gives
\eqref{input} with ineffective constants.

The point of \eqref{input} is that we can make the logarithmic
saving larger than any fixed cost of handling the coefficients
and the boundaries of the box. We spell this out since a result
with unspecified dependence on fixed coefficients would not suffice.

We first count with $\Lambda$ in place of each prime indicator,
with all functions extended by zero off $[1,Q]$. This extension
incorporates the linear cuts on $\mathcal B$. We claim that we
can replace each factor by $\Lambda_w$ at total cost
$O_{k,E}(W^2 Q^l(\log Q)^{-E})$ for any fixed $E$.
Truncate $\ind_{(q,r)=1}=\sum_{m\mid(q,r)}\mu(m)$ at
$m\le(\log Q)^{E+J+3}$. The sum of the discarded indicator
bounds over pairs is at most $W^2\sum_{m>(\log Q)^{E+J+3}}m^{-2}$,
and both functions are $O(\log Q)$.

Take a prime $P\asymp_k Q(\log Q)^2$ larger than $10J Q(\log Q)^2$.
All forms on $\mathcal B$ fit in $(-P/2,P/2)$, and their
coefficient vectors remain pairwise independent modulo $P$.
Embed the zero-extended functions in $\FF_P$. For the difference,
its $U^J(\FF_P)$ norm is at most the right side of \eqref{input}
with $d=J$. Indeed cubes with vertices in $[1,Q]$ lift exactly
from this group. Each alternating sum around a two-dimensional
face is divisible by $P$ and has magnitude below $2Q<P$, so it
vanishes over the integers. The base point and its neighbours
then determine all vertices. The group norm of the interval
indicator is at most one.
For fixed $m$, every box cutoff with the divisibility imposed
is a product of $l+2$ progression indicators. Each has Fourier
coefficients of total absolute value $O(\log P)$ in the normalized
expansion. Indeed a progression of length $R$ and nonzero step
$b$ has coefficient at frequency $a$ bounded by
$P^{-1}\min(R,1/(2\|ab/P\|_{\TT}))$ for $a\ne0$.
Multiplication by $b$ permutes the nonzero residues.

For each Fourier term replace the factors one at a time. A normalized sum
with the difference in one position is bounded by
\[
      O_k((\log Q)^{J-1})
                   \|\Lambda-\Lambda_w\|_{U^J(\FF_P)} .
\]
For details, any linear phase on the variables is a product of
a phase through that position's form $L$ and a phase through
a complementary coordinate projection. Include the second phase
as one extra bounded factor depending on a projection with kernel
a line on which $L$ is nonzero. Such a projection is obtained by
dropping any coordinate appearing in $L$. For each of the other
$J-1$ forms choose a direction in its kernel on which $L$ is
nonzero. Average over translations in the chosen direction and
apply Cauchy--Schwarz to the other variables and previous
increments. This removes one bounded factor at a time after
division by the supremum bounds. After $J$ steps the shifts of
$L$ are independent uniform field elements. Indeed, at each step the remaining copies of the removed
factor depend only on the old increments and the translate
modulo the chosen direction. The new difference in the argument
of $L$ is a nonzero scalar times a fresh uniform shift. After
the last step the surviving average is the $2^J$th power of
the $U^J$ norm. A linear phase disappears after two differences.
Thus for a fixed modulus $m$ the total loss for all $J$ replacements
is at most a constant times
$J P^{l+2}(\log P)^{l+2}(\log Q)^{J-1}/(W^2 Q^l)$.
For clarity, put $D=l+2$. Since $P^D/(W^2Q^l)\ll_k
(\log Q)^{2D+1}$, the loss including Fourier coefficients and
undifferenced factors is $O_k((\log Q)^{3D+J})$ per modulus.
The truncation costs at most $(\log Q)^{E+J+3}$, so taking
$A=2E+2J+3D+4$ in \eqref{input} suffices.

With the model weights the cost of ignoring common prime
divisors of $q,r$ above $w$ is
$O_k(W^2Q^l(\log Q)^J/w)$. At each $p<w$ the excluded density
is at most $J/p+1/p^2$. Apply the two Bonferroni bounds at
orders $2\lfloor(\log Q)^{1/3}\rfloor$ and one higher.
All moduli are at most $w^{2(\log Q)^{1/3}+1}=Q^{o(1)}$.
In a single residue class modulo $m$ the lattice count in
$\mathcal D$ is its volume divided by $m^{l+2}$ with error
$O_k((Q/m+1)^{l+1})$. This follows by covering its bounded
number of flat faces with grid cubes. Summing all classes
and moduli costs $Q^{l+1+o(1)}$. In the independent local model
the gap between the two expansions is at most
$(C_k\log\log Q)^j/j!$ at the odd order $j$.
After multiplying by the model normalization this still saves
any logarithmic power. This gives the main term of the weighted
count up to the product at $w$. The remaining factors contribute
$1+O_k(1/w)$ by \eqref{excep}, since the offset differences have
size below $w$. Also $\SSS\ll_k(\log\log Q)^{O_k(1)}$ by using
the trivial bound up to $3(\log Q)^2$ and \eqref{excep} beyond.

Finally discard proper prime powers and values below
$Q/(\log Q)^{J+4}$. For a fixed form the proportion of points
in the full ambient box affected is
$O_k(Q^{-1/2}\log Q+(\log Q)^{-J-4})$, by varying its anchor
coordinate. Both the unweighted cost times $(\log Q)^J$ and
the weighted cost are acceptable. Elsewhere the product of
logarithms for prime values is
$(\log Q)^J(1+O_k(\log\log Q/\log Q))$. The bound on $\SSS$
absorbs this relative error in \eqref{lin}.
\end{proof}

\subsection{Averaging over the offsets}

\begin{lemma}\label{average}
Uniformly for $1\le B\le H$ and boxes
$\mathcal B\subset[-B,B]^{n_0}$,
\[
   H^{-n_0}\sum_{\mathbf z/H\in\mathcal B}^{*}\SSS(\mathbf z)
     =\frac{\vol(\mathcal B)}{\zeta(2)}
                      +O_k(B^{n_0}H^{-1/4}).
\]
The anchor offsets are fixed at zero and are omitted from the
$n_0$ coordinates in the box.
\end{lemma}
\begin{proof}
For squarefree $d$ let $b_d=\prod_{p\mid d}(\beta_p-1)$.
For starred lists,
\[
 \sum_{d>D_0}|b_d|\le
 D_0^{-1/2}\prod_p(1+\sqrt p\,|\beta_p-1|)
       \ll_{k,\nu} D_0^{-1/2}H^\nu
\]
for any $\nu>0$. In fact \eqref{excep} gives a convergent
product away from $D(\mathbf z)$, and
$\prod_{p\mid D(\mathbf z)}(1+C_k/\sqrt p)\ll_{k,\eta}
D(\mathbf z)^\eta$ for every $\eta>0$ by separating a fixed
initial segment. Since $D(\mathbf z)\ll_k H^{O_k(1)}$ the
claim follows.

For $d\le D_0=H^{2/3}$, extend $b_d$ to all lists. It has
absolute value $\ll_{k,\nu} d^{-1+\nu}$. The cost of including
coincidences in its normalized sum is
$O_{k,\nu}(d^{-1+\nu} B^{n_0}H^{-2})$, since two coordinates
are determined by the others. Over all lists, replacing the
residue counts by their volumes gives a further error
$O_{k,\nu}(d^{-1+\nu}B^{n_0}d/H)$ by counting in each
coordinate modulo $d$.

For uniform offsets modulo $p$, first condition on $(q,r)\ne(0,0)$
and the anchor variables. The anchor forms must all be nonzero.
Each other form is then independently uniform since at least
one of $q,r$ is nonzero. Averaging also over the anchors and
$(q,r)$ gives $\EE\beta_p=1-1/p^2$. The Chinese remainder
theorem gives $\EE b_d=\mu(d)/d^2$. This accounts for the
factor $1/\zeta(2)$ even when we average two copies, since the
denominators $q,r$ are shared.
Summing the errors, extending the mean series with cost
$O(B^{n_0}/D_0)$ and choosing $\nu$ small proves the lemma.
\end{proof}

\section{Concentration on the retained intervals}\label{sec:conc}

For $l=1,2$ and $n_0=2l(k-1)$ choose a common
$\kappa=1/(100(4k+8))$ and put
\[
          \delta=H^{-\kappa/16},\qquad h=H^{-\kappa}.
\]
We will prove, for some $c=c(k)>0$,
\begin{equation}\label{firsttwo}
    \int_{\cm_\delta}\Rk_k(F;\alpha)^l\,d\alpha
                     = |F|^l+O_{k,F}(H^{-c}) .
\end{equation}
The two identities suffice for concentration on the retained
intervals. Extending the second identity to the whole circle
would give the wrong answer even for pairs.

Write $A_\nu=a_\nu/Q$ and $Z_{\nu i}=z_{\nu i}/H$.
For a vector $Z=(U,V)$ define
\[
     D_{x,y}(Z)=xU+yV,\qquad
     G_{x,y,t}(Z)=tU/y-(1-t)V/x.
\]
For a copy $\nu$, let $f_\nu$ be the indicator of the event
\[
  \left((A_\nu+D_{x,y}(Z_{\nu i}))_{i=1}^k,
          (G_{x,y,t}(Z_{\nu i}))_{i=2}^k\right)\in F .
\]
With $\Tg_\delta=\{(x,y)\in[\delta,1]^2:x+y>1\}$, the
left side of \eqref{firsttwo} equals
\begin{equation}\label{total}
\frac{1}{W^2 N^l}
  \sum_{\substack{q,r,\mathbf a\\(q,r)=1\\(x,y)\in\Tg_\delta}}
  \sum_{\mathbf z}^{*}
   \prod_{\nu,i}\ind_{\Pc}(L_{\nu i})
                  \int_0^1\prod_\nu f_\nu\,\frac{dt}{xy}.
\end{equation}
Indeed for integers the condition $x+y>1$ means $q+r>M$.
This is the Farey partition and \eqref{move}, with no
multiplicity. We sum $1\le a_\nu\le Q$ and may use
$|Z_{\nu i}|_\infty\le B=C_F/\delta$ for a sufficiently large
$C_F\ge1$. In particular the offset bound in Lemma~\ref{count}
holds for large $N$.

We justify replacing \eqref{total} with the integral
\begin{equation}\label{limit}
  \frac1{\zeta(2)}\int_{\Tg_\delta}\int_0^1
  \int_{[0,1]^l}\int_{\RR^{n_0}}
        \prod_\nu f_\nu\,d\mathbf Z\,d\mathbf A\,dt\,\frac{dx\,dy}{xy}
\end{equation}
up to $O_{k,F}(H^{-c})$. Use a grid of mesh at most $h$ in
$(x,y,t,\mathbf A,\mathbf Z)$, on the box
$[\delta,1]^2\times[0,1]^{1+l}\times[-B,B]^{n_0}$.
There are $O_{k,F}((B/h)^{3+l+n_0})$ boxes of comparable
mesh. For an upper bound take those meeting the specified
region, and for a lower bound take those lying inside, with
half-open boundary conventions. On an inside box all the linear
forms have values in $(0,Q]$, except possibly at zero. We may
reserve the zero faces for the boundary boxes.

For each box use Lemma~\ref{count} for fixed offsets. Its volume
term is at most the full volume in $(x,y,\mathbf A)$ times
$W^2Q^l$, with equality in an inside box. Thus Lemma~\ref{average}
can be applied on the offset box. The common normalization is
\[
  \frac{Q^l}{N^l(\log Q)^J}=
   H^{-n_0}\left(\frac{Q}{N\log Q}\right)^J
              =H^{-n_0}(1+O_k(H^{-2}))
\]
by the prime number theorem. Bounding $1/(xy)$ by $\delta^{-2}$
and using the supremum or infimum on each box gives an additive
error of at most
$O_{k,F}(\delta^{-2}B^{n_0} H^{-1/4})$ per box, including
the prime-count error summed over offsets. The grid size and
the choice of $\kappa$ make the total $O_{k,F}(H^{-1/8})$.

The weight varies by $O(h\delta^{-3})$ per box. The defining
coordinates of $F$ vary by $O_F(h\delta^{-3})$ as well,
by differentiation. At fixed $x,y,t$, the map from
$(\mathbf A,\mathbf Z)$ to the arguments of the $l$ indicators
has absolute Jacobian one by \eqref{move}. Hence the boundary
boxes for these indicators have volume $O_{k,F}(h\delta^{-3})$
in total, by enlargement of the finitely many faces. The boxes
meeting $x+y=1$ and the support have volume $O_{k,F}(h)$
by the same change of variables. The full support in these
coordinates has bounded volume. Including the weight, the
integration error is $O_{k,F}(h\delta^{-5})$. These are power
savings in $H$ and establish the replacement.

In \eqref{limit}, the same change of variables gives $|F|^l$
for the two innermost integrals. The mark of the first entry
in each copy is $A_\nu$, so its range is already correct.
Finally
\[
   \int_{\Tg_\delta}\frac{dx\,dy}{xy}
    =\int_0^1\frac{-\log(1-x)}x\,dx+O(\delta)
    =\zeta(2)+O(\delta).
\]
This proves \eqref{firsttwo}. Subtracting twice $|F|$ times the
first moment from the second and adding
$|F|^2|\cm_\delta|$ gives an integrated squared error
$O_{k,F}(H^{-c}+\delta)$ on $\cm_\delta$. Chebyshev's
inequality and $|\TT\setminus\cm_\delta|\ll\delta$ prove
Theorem~\ref{concentration}. For example, the estimates above
allow $c_k=\kappa/32$ since $\delta=H^{-\kappa/16}$ and
$H\asymp(\log N)^{1/2}$.

\section{Exceptional correlations and the moment threshold}\label{sec:exception}

A large count can arise in two ways. Many different prime
differences may fit the window, or the same difference may
occur unusually often. We first bound the second effect by
counting primes that satisfy several prescribed shifts. For a nonzero integer $d$ put
\[
       F_0(d)=\prod_{p\mid d}(1+C_k/p),
\]
with $C_k$ sufficiently large. Every fixed positive moment of
$F_0$ has bounded mean on $1\le d\le T$ uniformly in $T$.
Indeed expand the power over squarefree divisors and bound the
mean by $\prod_p(1+O_k(1/p^2))$ with the constant also depending
on the moment. Also $F_0(d)\ll_k(\log\log(10+|d|))^{O_k(1)}$
by splitting the prime divisors at $\log(10+|d|)$ and using
Mertens' bound on the smaller primes.

\begin{lemma}\label{tuple}
For distinct integer shifts $d_1=0,d_2,\ldots,d_k$ with
$|d_i|\le Q$,
\[
      \#\{1\le a\le Q: a+d_i\in\Pc\ \forall i\}
       \ll_k \frac Q{(\log Q)^k}\prod_{i<j} F_0(d_i-d_j).
\]
\end{lemma}
\begin{proof}
Let $z=Q^{1/10}$. Use the primes $2k<p\le z$ dividing none of
the differences. Each such prime excludes $k$ residue classes.
Values of one form equal to a sieving prime cost $O_k(z)$.
For a squarefree product $m$ of allowed primes put
$g(m)=\prod_{p\mid m}k/p$ and $h(m)=\prod_{p\mid m}k/(p-k)$.
The count failing at every prime of $m$ is
$Qg(m)+O(k^{\omega(m)})$, where $\omega(m)$ counts distinct
prime divisors.

For clarity, put $G=\sum_{m\le z}h(m)$ on this support.
For squarefree supported $d\le z$ choose real weights by
\[
       \sum_{\substack{d\le z\\m\mid d}}\lambda_d g(d)
                             =\mu(m) h(m)/G .
\]
M\"obius inversion gives $\lambda_1=1$ and
$|\lambda_d|\le1/g(d)\le d$. For each $a$ square the sum of
$\lambda_d$ over $d$ at all of whose primes $a$ fails. This
majorizes the surviving indicator. The main coefficient is
\[
   \sum_{d,e}\lambda_d\lambda_e g([d,e])
   =\sum_{m\le z}\frac1{h(m)}
         \left(\sum_{m\mid d}\lambda_d g(d)\right)^2=\frac1G,
\]
using $1/g(n)=\sum_{m\mid n}1/h(m)$. The total error is
$O_{k,\eta}(z^{4+\eta})$ for each $\eta>0$ by the divisor bound.
Restrict the Euler product for $G$ to allowed primes up to
$z^{c_k'}$. Under its normalized product weights the expectation
of $\log m$ is $\sum k\log p/p\le(\log z)/2$ if $c_k'$ is small
enough. Thus $G$ is at least half this restricted product.
Mertens' theorem bounds the product below by a constant times
$(\log Q)^k/\prod_{i<j}F_0(d_i-d_j)$, as required.
\end{proof}

\subsection{Which intervals can contribute?}

Put $Y=Q/N\asymp\log Q$. Consider the integer points in
\begin{equation}\label{paral}
            |d|\le Q,\qquad |d\alpha-n|\le s/N .
\end{equation}
For large $N$ there is at most one $n$ for each $d$.
If the set contains two independent vectors, it has $O_s(Y)$
points. Indeed triangulate their convex hull using all its
lattice points, including boundary points. With $m$ vertices
in the triangulation there are at least $m-2$ nondegenerate
triangles, each of area at least $1/2$, in area $4sY$.
Choose the $k-1$ nonzero offsets from these points. By
Lemma~\ref{tuple}, after dividing by $N$,
\[
               R_k(s;\alpha)\ll_{s,k}(\log\log Q)^{O_k(1)} .
\]
Consequently on this part of the circle every fixed positive
moment of $E_N$ tends to zero. Split at a fixed positive error,
use \eqref{conc} above it, and let the splitting value decrease
to zero. The contribution to any moment from $R_k\le (2s)^{k-1}$
also tends to zero by boundedness and \eqref{conc}.

If zero is the only point then $R_k=0$. The remaining case
is the source of the large moments. When the nonzero points
all lie on one line through zero, they are
multiples of a primitive $(q,a)$, with $1\le q\le Q$. The
positive multiples are indexed by $1\le j\le L$, where
\[
         L=\left\lfloor\min\left(\frac Qq,
                   \frac{s}{N|q\alpha-a|}\right)\right\rfloor .
\]
The second bound is infinite at exact equality.
Writing the offsets as $j_i q$ with $|j_i|\le L$ and $j_1=0$,
we have $F_0((j_i-j_h)q)\le F_0(q)F_0(j_i-j_h)$ for distinct
indices. H\"older's inequality and the moment bound for $F_0$
give
\[
   \sum_{j_2,\ldots,j_k}^{\ne}\prod_{i<h}F_0(j_i-j_h)
                              \ll_k L^{k-1}.
\]
Indeed each nonzero difference has $O_k(L^{k-2})$ representations
in the box, also when one of the indices is fixed at zero.
Lemma~\ref{tuple} now gives
\begin{equation}\label{rankone}
        R_k(s;\alpha)\ll_k
        F_0(q)^{\binom k2}(L/Y)^{k-1}.
\end{equation}

We refer to these intervals, where all differences lie on a
single line, as the rank-one regions. For $b=r(k-1)\ge2$ put $A_b=N^{b-1}/Q$. Let $\mathcal A(q,T)$
be the union on the circle of the arcs of radius $T/(NQ)$
about the reduced fractions of denominator $q$, allowing
$0/1$. For any set $\mathcal D\subset[1,Q]\cap\ZZ$, the
integral of $R_k^r$ over the rank-one regions with primitive
denominator $q\in\mathcal D$ is bounded above by
\begin{equation}\label{tailmass}
  C_{k,r,s} A_b
     \sum_{q\in\mathcal D}\frac{F_0(q)^{r\binom k2}}{q^{b-1}} .
\end{equation}
If the respective arcs $\mathcal A(q,T)$ are omitted, one
can insert the additional factor $T^{1-b}$ for $T\ge1$.
Indeed $a$ is the nearest integer to $q\alpha$ on this region.
With $t=NQ(\alpha-a/q)$ we have
$L/Y\le(N/q)\min(1,s/|t|)$. There are at most $q$ possible
reduced centers modulo one. Integrate in $t$, using the tail
of $\min(1,s/|t|)^b$ for the second assertion.

At $b=2$ the bound \eqref{tailmass} for all $q$ is $O(1)$,
by the bounded mean of the power of $F_0$ and $N\log Q/Q\sim1$.
For $b>2$ it is $O(A_b)$. For $b<2$ the bounded moment at
$2/(k-1)$ makes $E_N^r$ uniformly integrable. Convergence in
probability therefore proves the first case of \eqref{momd}.

\subsection{The profile near a rational}

Fix $0<\eta<1$ and $W\ge1$. For any $1\le R=o(N)$ the arcs
with $q\le R$ are disjoint for large $N$, since $2W/(NQ)<1/R^2$. For $|t|\le W$ and $\alpha=a/q+t/(NQ)$ with
$(a,q)=1$, we have the equivalence
\begin{equation}\label{arc}
 \|(p-p')\alpha\|_{\TT}\le s/N\quad\Longleftrightarrow\quad
 p\equiv p'\pmod q,\qquad |t|\,|p-p'|\le sQ .
\end{equation}
Indeed any nonzero residue has distance at least $1/q$ before
the perturbation, and the perturbation is at most $W/N$.
Consequently the normalized statistic
\[
    B_q(t)=\left(\frac{\varphi(q)}N\right)^{k-1}
                  R_k(s;a/q+t/(NQ))
\]
is independent of the numerator.

\begin{lemma}\label{profile}
For each fixed $q$, $B_q(t)\to V_{k,s}(t)$ uniformly on
$[-W,W]$. Moreover
\begin{equation}\label{meanprofile}
 \frac{1}{\log N}
 \sum_{q\le N^{1-\eta}}\frac1{\varphi(q)}
    \sup_{|t|\le W}|B_q(t)-V_{k,s}(t)|\longrightarrow0.
\end{equation}
For every $1\le R=o(N)$ we have
\begin{equation}\label{shortmean}
    \frac1R\sum_{q\le R}\sup_{|t|\le W}|B_q(t)-V_{k,s}(t)|
                       =o(1).
\end{equation}
On the shorter range $q\le N^{1-\eta}$ we also have
$B_q(t)\ll_{\eta,k}1$.
\end{lemma}

\begin{proof}
On a reduced residue class $c$ set
\[
 \nu_{q,c}=\frac{\varphi(q)}N
      \sum_{\substack{p\in\Pc\\p\equiv c\bmod q}}\delta_{p/Q},
 \quad D_{q,c}=\sup_{0\le x\le1}|\nu_{q,c}([0,x])-x|,
 \quad \overline D_q=\frac1{\varphi(q)}\sum_c^*D_{q,c}.
\]
Write $m_{q,c}=\nu_{q,c}([0,1])$. A nonreduced class contains
at most one prime and gives no distinct tuple. By \eqref{arc},
$B_q(t)$ is the average over reduced classes of
\[
     \int \prod_{i=2}^k\ind_{\{|t(x_i-x_1)|\le s\}}\,
                             d\nu_{q,c}^{\otimes k}(\mathbf x)
\]
with repeats excluded. For each class its difference from
$V_{k,s}(t)$ is bounded in absolute value by
\[
 C_k(1+m_{q,c})^{k-1}\big(D_{q,c}+\varphi(q)/N\big).
\]
Indeed each section in a single variable is an interval, so replacing
one measure costs at most twice the discrepancy times the other
masses. Each repeated pair costs at most the atom size $\varphi(q)/N$
times $m_{q,c}^{k-1}$. For fixed $q$ the prime number theorem in
progressions and a finite grid suffice. For $q\le N^{1-\eta}$
Brun--Titchmarsh \cite[p.~74]{Kum} gives $m_{q,c}\ll_\eta1$.

We now average the discrepancies. Recall
\begin{equation}\label{eulerphi}
    \sum_{q\le R}\frac1{\varphi(q)}=C_\varphi\log R+O(1).
\end{equation}
To see this, expand $q/\varphi(q)$ as $\sum_{d\mid q}\mu^2(d)/\varphi(d)$
and sum the resulting harmonic series. The error is bounded
because $\sum_d\mu^2(d)\log(2d)/(d\varphi(d))$ converges.
For each fixed $x\in(0,1]$ the Barban--Davenport--Halberstam
theorem \cite[Theorem 5.3]{Kum} gives
\[
 \sum_{q\le R}\sum_c^*
 \left|\psi(xQ;q,c)-\frac{xQ}{\varphi(q)}\right|^2
     \ll_{x} Q^2(\log Q)^{-4}+RQ\log Q,
 \quad
 \psi(y;q,c)=\sum_{\substack{n\le y\\ n\equiv c\bmod q}}\Lambda(n).
\]
Write $\Delta_{q,c}=\psi(xQ;q,c)-xQ/\varphi(q)$. Two
applications of Cauchy--Schwarz give, in the respective ranges below,
\[
   \frac1{RQ}\sum_{q\le R}\sum_c^*|\Delta_{q,c}|=o(1),
   \qquad
   \frac1Q\sum_{q\le R}\frac1{\varphi(q)}
                        \sum_c^*|\Delta_{q,c}|=o(1).
\]
In the first estimate $R=o(N)$ suffices. The sum of squared
weights is at most $R^2$, so the bound is
$O_x((\log Q)^{-2}+\sqrt{R\log Q/Q})$. In the second estimate
we only use $R\le N^{1-\eta}$. The squared weights sum to
$\sum_{q\le R}1/\varphi(q)\ll\log(2R)$, giving $o(1)$ in this range.

For each $q$, replacing $\psi(xQ;q,c)/Q$ by
$\pi(xQ;q,c)/N$ costs $o(1)$ after summing absolute errors
over reduced classes, uniformly in $q$. Indeed the total weight
of proper prime powers is $o(Q)$ and
$\sum_{p\le Q}|1/N-(\log p)/Q|=o(1)$ by the prime number
theorem. Here $\pi(xQ;q,c)$ counts primes up to $xQ$ in the
indicated class. Thus with
\[
  D_q(x)=\frac1{\varphi(q)}\sum_c^*
         |\nu_{q,c}([0,x])-x|
\]
we get $R^{-1}\sum_{q\le R}D_q(x)=o(1)$ and
$(\log N)^{-1}\sum_{q\le R}D_q(x)/\varphi(q)=o(1)$.
The same is immediate at $x=0$. On a grid of mesh $1/m$,
monotonicity yields
$\overline D_q\le 1/m+\sum_{i=0}^m D_q(i/m)$.
Take $N\to\infty$ for fixed $m$, then let $m$ increase. This proves
the same estimates with $\overline D_q$ in place of $D_q(x)$.
The bounded masses on the shorter range give \eqref{meanprofile}.

On the longer range we need only an average bound for high moments.
For each fixed integer $j\ge1$,
\[
 \frac1R\sum_{q\le R}\frac1{\varphi(q)}
                      \sum_c^* m_{q,c}^j\ll_j1 \qquad(1\le R\le N).
\]
To see this, group the $j$ primes by their number $l$ of distinct
values. For $l\ge2$ the offsets from the first prime are multiples
of $q$ of size at most $Q$. The proof of \eqref{rankone} with
$L=\lfloor Q/q\rfloor$ and $l$ in place of $k$ bounds their tuple
count by $O_j(N(N/q)^{l-1} F(q))$, where $F$ is a fixed power
of a product of the form $F_0$ with constant chosen for $j$.
For $l=1$ the count is at most $N$. Multiplication by
$\varphi(q)^{j-1}/N^j$ costs at most a factor $(q/N)^{j-l}$
in the resulting bound $O_j(F(q))$. Now use the bounded mean of $F$.

For $m_{q,c}\le A$ the averaged error is
$O_{k,A}(R^{-1}\sum_{q\le R}\overline D_q+R/N)=o(1)$.
For $m_{q,c}>A\ge1$, use $D_{q,c}\le\max(1,m_{q,c})$ and
$\varphi(q)/N\le1$ to bound the error by $O_k(m_{q,c}^{k+1}/A)$.
Send $A$ to infinity to obtain \eqref{shortmean}.
\end{proof}

\subsection{Evaluation of the moments}

On $\mathcal A(q,T)$ write
\[
     \frac{\varphi(q)^{k-1}}{N^{k-1}}E_N(\alpha)
     = \left|B_q(t)-(2s\varphi(q)/N)^{k-1}\right|=:B_q^*(t).
\]
The subtracted term tends to zero uniformly for $q\le N^{1-\eta}$.
For $0\le u<v<1$ choose $\eta=1-v$. At $b=2$ the integral
over the disjoint arcs with $N^u\le q\le N^v$ equals
\[
    \frac NQ\sum_{N^u\le q\le N^v}\frac1{\varphi(q)}
                   \int_{-T}^T B_q^*(t)^r\,dt .
\]
By Lemma~\ref{profile} and uniform continuity of the power
on bounded intervals, replacing $B_q^*$ by $V_{k,s}$ costs
$o(1)$. For instance, split at a fixed positive discrepancy
and use \eqref{meanprofile} above that discrepancy.
Equation~\eqref{eulerphi} and $N\log N/Q\to1$ prove the
stated formula for logarithmic ranges. The same calculation
holds for any fixed $0<T<1$ by restriction.

To pass to the whole circle take $u=0$ and $v=1-\eta$.
Outside these arcs the part with two independent vectors and the bounded
negative errors contribute $o(1)$. By \eqref{tailmass} the
remaining contribution is at most
\[
  O_{s,k,r}\left(T^{-1}+
                  \frac NQ(1+\log(Q/N^{1-\eta}))\right).
\]
The implicit constant is independent of $\eta,T$. Let $N$
tend to infinity, then $\eta\downarrow0$ and $T\to\infty$.
This proves the critical limit. For $b>2$ first retain
$q\le D$ for fixed $D$, divide by $A_b$, and use the same
change of variables. The limit on these arcs is
\[
     \sum_{q\le D}\varphi(q)^{1-b}
                \int_{-T}^T V_{k,s}(t)^r\,dt .
\]
The omitted contribution after division by $A_b$ is at most
$O_{s,k,r}(T^{1-b}+D^{2-b})+o(1)$ by \eqref{tailmass}
and the bounded mean of the powers of $F_0$. The series in
\eqref{momd} converges by $q/\varphi(q)\ll\log\log(10+q)$. Sending $T,D$ to
infinity proves the supercritical asymptotic.

The lower bound for the exceptional measure follows from the
interval estimate below.

\section{Large values over an entire range of sample sizes}\label{sec:blocks}

We now prove Theorem~\ref{peaks}. The argument in this section
uses Lemma~\ref{tuple} but needs no uniformity estimate for
linear forms in primes. Put $L=2^j$, $P=p_{2L}$, $Y=P/L\asymp j$,
where $p_n$ denotes the $n$th prime. For $\alpha\in\TT$ let
\[
 \mathcal D=\{1\le d\le P:\|d\alpha\|_{\TT}\le 2s/L\},
 \qquad S(\alpha)=\sum_{d\in\mathcal D} F_0(d)^{\binom k2}.
\]
For any $L\le N<2L$, every nonzero pairwise difference of the
primes in a counted tuple belongs in absolute value to $\mathcal D$.
Apply Lemma~\ref{tuple} with upper limit $P$ and use the
arithmetic--geometric mean inequality to bound the product
of the factors $F_0$ by the average of their powers of order
$\binom k2$. Once a particular absolute difference is
fixed, there are at most $O_k(|\mathcal D|^{k-2})$ choices for
the other offsets relative to the anchor. Indeed, fixing an edge
determines one offset up to two choices given the others.
Consequently
\begin{equation}\label{compareblock}
 \max_{L\le N<2L} R_{k,N}(s;\alpha)
    \ll_k Y^{1-k}|\mathcal D|^{k-2} S(\alpha)
    \ll_k (S(\alpha)/Y)^{k-1},
\end{equation}
with the empty case understood separately.

\subsection{An upper bound uniform over the block}

Expand $F_0(d)^{\binom k2}=\sum_{m\mid d}c_m$. The coefficients
are multiplicative, nonnegative, supported on squarefree integers,
and $c_p=O_k(1/p)$. In particular $\sum_m c_m/\sqrt m<\infty$.
Write $S_m$ for the number of multiples of $m$ in $\mathcal D$.
For every measurable $E\subset\TT$ we claim that
\begin{equation}\label{rare}
       \int_E S_m(\alpha)\,d\alpha
              \ll_s |E|Y/m+\sqrt{|E|Y/m}.
\end{equation}
The count is that of integer points with $1\le u\le P/m$
and $|um\alpha-v|\le 2s/L$. Include the negatives and zero.
If the resulting set spans the plane, the triangle area
argument of \eqref{paral} gives $S_m\ll_s Y/m$, since there
are at least five points. Otherwise the positive points are
multiples of a single primitive vector. If $S_m>h>0$, its
first coordinate $b$ satisfies
\[
         1\le b\le P/(mh),\qquad \|bm\alpha\|_{\TT}\le 2s/(Lh).
\]
The union over $b$ has measure at most $4sY/(mh^2)$.
Integrating $\min(|E|,4sY/(mh^2))$ in $h>0$ proves
\eqref{rare}. The estimate includes the case of no positive
point.

Multiply by $c_m$ and sum. Both terms converge, giving
$\int_E S\ll_{k,s}Y|E|+\sqrt{Y|E|}$. On the event that the
maximum in \eqref{compareblock} exceeds $T^{k-1}$, we have
$S\gg_k TY$. Taking this event for $E$ and absorbing the
linear term when $T\ge T_0(k,s)$ yields
\begin{equation}\label{event}
   \left|\left\{\max_{L\le N<2L}R_{k,N}(s;\alpha)>T^{k-1}
         \right\}\right|\ll_{s,k}\frac1{jT^2}.
\end{equation}
Borel--Cantelli proves the convergence assertion.

\subsection{A lower bound throughout the block}

Choose $\delta>0$ small in terms of $k$. Fix any constant
$B\ge2$. For every reduced fraction with $q\le\delta L/T$ take
the arc
\begin{equation}\label{lowerarc}
       \|\alpha-a/q\|_{\TT}\le \rho_j=\frac{c_{s,B}}{j4^j}.
\end{equation}
Take $c_{s,B}>0$ sufficiently small. The prime number theorem
gives $p_{\lfloor BL\rfloor}\ll_B Lj$. Hence for every
$L\le N<BL$ the primes in the same class modulo $q$ give
mutual displacements at most $s/N$. At least half of the
first $N$ primes belong to classes of size at least $N/(2q)$.
Each of them gives at least $(N/(4q))^{k-1}$ ordered choices
of partners for sufficiently small $\delta$ and $T\ge1$.
Thus $R_{k,N}(s;\alpha)>T^{k-1}$ on these arcs for all
$L\le N<BL$.

At fixed $j$ these arcs are disjoint for large $j$. Since
$\sum_{q\le D}\varphi(q)\asymp D^2$ for $D\ge1$, their total
measure is $\asymp_{k,s,B}1/(jT^2)$ whenever
$1\le T\le\delta L$. This proves the lower bound in
Theorem~\ref{mom} by taking $T$ fixed and sufficiently large.

For the divergent case put $D_j=\delta 2^j/T_j$ and discard
$j$ with $D_j<1$, which cost a convergent series. Set
\[
      r(q)=\sup_{\substack{j\in\mathcal J\\q\le D_j}}\rho_j ,
          \qquad \sup\varnothing=0 .
\]
For each $q$ the sum of the admissible radii is at most
$4r(q)/3$ by geometric decay. Therefore
\[
      \sum_q\varphi(q)r(q)
        \gg\sum_{j\in\mathcal J,\ D_j\ge1}\rho_j
                         \sum_{q\le D_j}\varphi(q)=\infty .
\]
The Duffin--Schaeffer theorem of Koukoulopoulos and Maynard
\cite{KM}, with approximation function $q r(q)$, gives
infinitely many reduced approximations of radius $r(q)$ for
almost every multiplier. Each positive supremum is attained.
Only finitely many denominators come from any one block.
This proves the divergence assertion, without a monotonicity
condition on $T_j$.

Take all blocks and thresholds $(\log j)^{1/2\pm\eps}$ for
rational $0<\eps<1/2$, ignoring any initial terms below $T_0$.
The two series tests give \eqref{exponent}. Countably many
positive rational $s$ suffice by monotonicity. For a prescribed
subsequence meeting blocks with divergent $\sum 1/j$, use
all large integer constant thresholds in those blocks.
Finally, for almost every multiplier, \eqref{lowerarc} gives
intervals $[L,BL)$ on which the statistic exceeds any given
integer bound, for every integer $B\ge2$. Any set on which the
statistic stays bounded has lower natural density at most
$1/B$ for each such $B$, as claimed.

The same approximations give a visible effect on the gaps.
For any fixed integer $B\ge2$ and any $\varepsilon>0$, choose
$T$ large and the radius constant in \eqref{lowerarc} small.
Throughout each resulting block $[L,BL)$ all the points lie
in $q$ disjoint intervals of length at most $\varepsilon/N$
about the grid of denominator $q$. At most $q$ clockwise gaps
can leave the interval of their initial point, and $q/N$ can
be made smaller than $\varepsilon$. The divergence argument
gives infinitely many such blocks for almost every $\alpha$.
Letting $\varepsilon$ decrease along a countable sequence
gives a subsequential gap law concentrated at zero. Each finite
gap law has mean one, with the mean carried by the remaining
long gaps along this subsequence.

\section{How much of each rational neighborhood counts?}\label{sec:tail}

\begin{proof}[Proof of Theorem~\ref{tail}]
Put $D=N/T$. Thus $D\to\infty$ and $D=o(N)$. We
measure the size of the event $\mathcal E=\{R_k>T^{k-1}\}$
in units of $D^2/(NQ)$. Write
\[
           U(t)=V_{k,s}(t)^{1/(k-1)} .
\]
We will show that in these units the answer tends to
$\tfrac12 C_\varphi\int_\RR U(t)^2\,dt$. This integral is
positive and finite since $U(0)=1$, $U$ is continuous and $U(t)\ll_{k,s}(1+|t|)^{-1}$.

\paragraph{Keeping only the relevant fractions.}
Let $E$ be the part of $\mathcal E$ where \eqref{paral} contains
two independent vectors. Take the dyadic block of
Section~\ref{sec:blocks} containing $N$, with $Y_0=P/L\asymp\log N$.
Its larger parallelogram contains both vectors. Hence $S_1\ll_s Y_0$
on $E$ by the triangle argument, whereas $S\gg_k TY_0$ by
\eqref{compareblock}. For any fixed $A$ the contribution
$\sum_{m\le A}c_m S_m$ is $O_{k,s,A}(Y_0)$ there. Once $T$ is
large, integrating the remaining terms by \eqref{rare} gives
\[
 TY_0|E|\ll_{k,s}Y_0|E|+\sqrt{Y_0|E|}\sum_{m>A}c_m/\sqrt m .
\]
Absorb the first term. The convergent series has a vanishing tail,
so letting $A\to\infty$ after $N\to\infty$ gives
$|E|=o(1/(T^2\log N))$. This is where we use $T\to\infty$
without any prescribed rate.

On $\mathcal E\setminus E$ there is a nonzero offset, and all
points in \eqref{paral} lie on one line of primitive direction
$(q,a)$, $q>0$. Write $t=NQ(\alpha-a/q)$ using the nearest lift.
By \eqref{rankone} and the bound on $L/Y$ used in
\eqref{tailmass},
\begin{equation}\label{restrict}
       q\le \frac{C D}{1+|t|}\,F_0(q)^{k/2}
\end{equation}
for a constant $C=C(k,s)$. The exponent is $\binom k2/(k-1)$.

We record a useful bound. If $G\ge1$ and
$\sum_{q\le x}G(q)^3\ll x$ for $x\ge1$, then for $Z>0$,
$A>0$,
\begin{equation}\label{cut}
   \sum_{q\le ZG(q)}\varphi(q)\ll Z^2,\qquad
   \sum_{\substack{q>A\\q\le ZG(q)}}\varphi(q)\ll Z^3/A .
\end{equation}
Indeed on $L<q\le2L$ the latter condition implies
$G(q)>L/Z$. The sum on that interval is at most
$2L(Z/L)^3\sum_{q\le2L}G(q)^3\ll Z^3/L$, with an empty
sum if $2L<1$. Sum over $L=A,2A,\ldots$ for the second bound.
For the first, count $q\le Z$ directly and take $A=Z$ in
the second. Both $F_0(q)^{k/2}$ and $q/\varphi(q)$ qualify by
the divisor expansion at the start of Section~\ref{sec:exception}.

Fix $M,W\ge1$. Let $\mathcal U$ be the union of the intervals
\[
       \alpha=a/q+t/(NQ),\quad (a,q)=1,\quad
                       q\le MD,\quad |t|\le W
\]
on the circle, counting $0/1$ once. There are $\varphi(q)$
centers at each denominator and $d\alpha=dt/(NQ)$.
Apply \eqref{cut} to \eqref{restrict} with $Z=CD/(1+|t|)$.
The first bound integrated over $|t|>W$ and the second with
$A=MD$ integrated over all $t$ yield
\begin{equation}\label{outside}
       \frac{NQ}{D^2}|\mathcal E\setminus\mathcal U|
                    \ll_{k,s} W^{-1}+M^{-1}+o(1).
\end{equation}
This step uses only an upper bound, so overlaps would do no harm.

\paragraph{Measuring the retained intervals.}
For fixed $M,W$ we have $MD=o(N)$.
The intervals are disjoint since $2W/(NQ)<(MD)^{-2}$.
On each one \eqref{arc} makes the count independent of the
numerator. Since $R_k=(N/\varphi(q))^{k-1} B_q(t)$, we obtain
\begin{equation}\label{exacttail}
 \frac{NQ}{D^2}|\mathcal E\cap\mathcal U|
 =\int_{-W}^W\frac1{D^2}\sum_{q\le MD}\varphi(q)
     \ind_{\{\varphi(q)<D\, B_q(t)^{1/(k-1)}\}}\,dt .
\end{equation}
Fix $0<\rho<1$. By \eqref{shortmean} and
$|x^{1/(k-1)}-y^{1/(k-1)}|\le |x-y|^{1/(k-1)}$ for $x,y\ge0$,
all but $o(D)$ denominators
in this sum satisfy
\[
   \sup_{|t|\le W}\big|B_q(t)^{1/(k-1)}-U(t)\big|\le\rho .
\]
The omitted denominators have total weight $o(D^2)$ since
$\varphi(q)\le MD$. Thus in \eqref{exacttail} we can bound
the integral from below and above by replacing the root by
$(U(t)-\rho)_+$ and $U(t)+\rho$, respectively, up to $o(1)$.
Here $x_+=\max(x,0)$. This comparison avoids passing to the limit
inside a discontinuous indicator.

\paragraph{Counting by the totient.}
For $0\le y\le2$ put
\[
     J_D(y)=D^{-2}\sum_{\varphi(q)<Dy}\varphi(q).
\]
Removing the restriction $q\le MD$ in either comparison costs
$O(1/M)$ in the integrand by \eqref{cut} with $G(q)=q/\varphi(q)$
and $Z=2D$. The classical count of denominators by their totient
\cite[(1.1)]{Bateman} gives
$\#\{q:\varphi(q)\le x\}\sim C_\varphi x$.
The same holds with strict inequality by comparison at
$(1-\delta)x$ and $x$ for each fixed $\delta>0$.
Partial summation therefore gives
\[
           J_D(y)\longrightarrow \tfrac12 C_\varphi y^2 .
\]
Indeed if $A(x)=\#\{q:\varphi(q)<x\}$, the weighted sum below
$x$ is $xA(x)-\int_0^x A(v)\,dv$. Convergence is uniform on
$[0,2]$ by monotonicity and continuity of the limit.

For fixed $W,M,\rho$, take lower and upper limits as $N\to\infty$.
By \eqref{outside} and \eqref{exacttail} these are bounded below
and above by the integrals of $\tfrac12 C_\varphi (U-\rho)_+^2$
and $\tfrac12 C_\varphi (U+\rho)^2$ over $[-W,W]$, respectively,
up to errors $O_{k,s}(W^{-1}+W/M)$. Let $M\to\infty$ first,
then $\rho\downarrow0$, then $W\to\infty$.
This proves the desired limit since
$D^2/(NQ)=N/(QT^2)\sim 1/(T^2\log N)$.
Since $R_k\ge0$, a downward deviation of $T^{k-1}$ is impossible
once $T>2s$. The absolute error event then becomes
$R_k>T^{k-1}+(2s)^{k-1}$. The new threshold after taking the
$(k-1)$st root is asymptotic to $T$ and meets the same conditions.
\end{proof}

\paragraph{When the threshold is proportional to the sample.}
If $T/N\to c>0$ with $c\varphi(q)\ne1$ for every $q$, then
\[
 NQ\,\PP_\alpha(\mathcal E)\longrightarrow
 \sum_{q\ge1}\varphi(q)\,
 \big|\{t\in\RR: V_{k,s}(t)^{1/(k-1)}>c\varphi(q)\}\big|.
\]
Only finitely many terms are nonzero. Indeed the two-dimensional
part still costs $o(1/(NQ))$. Now \eqref{restrict} bounds both $q$
and $|t|$ by constants since $F_0(q)=q^{o(1)}$.
Enlarge these constants to cover the displayed limiting sets.
On the finitely many resulting arcs use \eqref{arc} and the
fixed-$q$ limit in Lemma~\ref{profile}. The profile equals one
for $|t|\le s$ and decreases strictly for $|t|>s$, since shrinking
the radius then shortens a positive measure of sections. Thus
the boundary has measure zero, and bounded convergence applies.
The exclusion on $c$ avoids equality on the whole flat part.

\section{From counts to consecutive gaps}\label{sec:gaps}

\begin{proof}[Proof of Corollary~\ref{density}]
Use the countable collection of all rational boxes, orders and
positive rational tolerances. For any one of these tests let $E_N$
be the exceptional set in \eqref{conc}. Since
\[
                 \sum_{N\ge3}\frac{|E_N|}{N\log N}<\infty ,
\]
for almost every $\alpha$ the failing indices have finite sum
of $1/(N\log N)$ for each test simultaneously. Fix such an
$\alpha$. For test $j$, remove a tail of its failing indices
of sum less than $2^{-j}$. The union of these tails has finite
sum, and on its complement every test eventually passes.
The removed indices have logarithmic density zero. Indeed split
their sum of $1/N$ up to $X$ at a fixed $X_0$ and bound the
tail after division by $\log X$ by the corresponding tail
of the finite series. Rational approximation from inside and
outside gives the result for all boxes. The order-one mark
counts follow from the prime number theorem.

We spell out how to pass from correlations to gaps. Choose
$p_1$ uniformly in $\Pc$ and center at $p_1\alpha$. The mixed
factorial moments of counts in disjoint bounded boxes relative
to this origin, with an interval restriction on the initial
mark, are precisely \eqref{stat} with one additional anchor.
Their limits describe a Poisson process of intensity $dt\,du$
on $\RR\times[0,1]$, with an independent uniform mark at the
anchor. The method of moments applies since all higher moments
are bounded along the chosen indices and the limiting moment
generating function is finite near zero. For a uniformly placed
origin $U$, the factorial moment for boxes $B_i$ is obtained
by summing over distinct primes with the weight
\[
   \frac1N\int_\RR
   \prod_i \ind_{B_i}\big(t+N\cent{(p_i-p_1)\alpha},p_i/Q\big)\,dt
\]
where each box is repeated as often as required by the moment.
This is a bounded Riemann integrable correlation test on bounded
displacements, so step approximation gives the same Poisson
limit at a random point of the circle.

In the first construction, order the points to the right within
a fixed interval. This operation is continuous except for ties
and endpoints, which have limiting probability zero. Let the
length grow after taking the limit. The chance of fewer than
any fixed number of points tends to zero. The gap and mark
claims now follow from the waiting times of the Poisson process.

Finally, from any subsequence of integers one can by \eqref{conc}
choose a further subsequence along which the failure probabilities
for the first $j$ rational tests at step $j$ sum to at most
$2^{-j}$. On this subsequence the same conclusions hold almost
surely by Borel--Cantelli. This subsequence criterion gives
convergence in probability of the local and gap laws on the
full sequence.
\end{proof}

\section{Moving the starting prime}\label{sec:windows}

Suppose we have the first $N$ primes but keep only a run
$I=\{a+1,\ldots,a+m\}\subseteq\{1,\ldots,N\}$ of indices.
We allow the run to depend on the observations. We always use the
mean spacing of the points we keep. Thus
\[
 R_{k,I}(s)=\frac1m\sum_{i_1,\ldots,i_k\in I}^{\ne}
       \prod_{\nu=2}^k
       \ind_{\{\|(p_{i_\nu}-p_{i_1})\alpha\|_{\TT}\le s/m\}} .
\]
Fix $0<\delta\le1$. Write $R_N^-$ and $R_N^+$ for the minimum
and maximum over runs with $m\ge\delta N$, suppressing $k,s,\alpha$
and $\delta$. Even the least crowded run has large peaks.

\begin{theorem}[Typical and exceptional runs]\label{runs}
For almost every $\alpha$, along one set of $N$ of logarithmic
density one, both extremes tend to $(2s)^{k-1}$ for every fixed
$k\ge2$, $s>0$ and $\delta$. For a uniform starting point among
the retained points, the next fixed number of clockwise gaps
multiplied by $m$ tend jointly to independent mean-one exponentials,
uniformly over the runs.

The series test of Theorem~\ref{peaks} holds with $R_N^+$ in
the convergence case and $R_N^-$ in the divergence case, with a
threshold constant also depending on $\delta$. In particular,
for almost every $\alpha$,
\[
 \limsup_{N\to\infty}\frac{\log(1+R_N^-)}{\log\log\log N}
 =\limsup_{N\to\infty}\frac{\log(1+R_N^+)}{\log\log\log N}
 =\frac{k-1}{2}.
\]
\end{theorem}

\begin{proof}
Use the set of good indices constructed in Section~\ref{sec:gaps}.
On it the box counts in \eqref{stat} converge uniformly over boxes
in any fixed compact region. Indeed a finite rational grid
sandwiches every box between an inner and an outer box of arbitrarily
small volume difference. The counts are positive measures.

Set $\lambda=m/N$, $p_0=0$ and
$J=(p_a/p_N,p_{a+m}/p_N]$. For a bounded displacement box $D$,
the run count with displacements scaled by $m$ is exactly
\[
             \lambda^{-1}\Rk_k(J^k\times\lambda^{-1}D;\alpha).
\]
Since $\max_{i\le N}|p_i/p_N-i/N|\to0$ by the prime number
theorem (or by checking a finite grid and using monotonicity),
$|J|=\lambda+o(1)$ uniformly. The last display therefore equals
$(|J|/\lambda)^k|D|+o(1)=|D|+o(1)$, since $\lambda\ge\delta$.
This proves the count assertion. For any sequence of chosen runs
the same argument works for every mixed factorial moment of
the neighbors. Section~\ref{sec:gaps} then gives the gap law.
Failure of uniformity for a bounded continuous test would select
a sequence contradicting that conclusion.

For the convergent series use
$R_N^+\le\delta^{-1}R_{k,N}(s/\delta)$ and multiply the threshold
$T_j$ in Theorem~\ref{peaks} by $\delta^{1/(k-1)}$.
For the divergent series use \eqref{lowerarc} with $B=2$ and
$q\le c_k\delta 2^j/T_j$. Throughout that block, primes in the
same residue class have mutual distance at most $s/N\le s/m$.
At least half of any $m$ retained primes belong to classes
with at least $m/(2q)$ retained members. Hence
\[
            R_{k,I}\ge\tfrac12(m/(4q))^{k-1}>T_j^{k-1}
\]
for small enough $c_k$ and $T_j\ge1$. Replacing the denominator
cutoff by a fixed multiple preserves the divergence argument
of Section~\ref{sec:blocks}. The two logarithmic thresholds used
there prove the formula. Countably many rational $s,\delta$
suffice by monotonicity, including $\delta=1$.
\end{proof}

\subsection{The size of a peak for an individual multiplier}

Let $\mu(\alpha)$ be the supremum of the exponents $\nu$ for
which $|\alpha-a/q|<q^{-\nu}$ holds for infinitely many reduced
fractions. For example, $\mu=2$ for every badly approximable
number. In contrast, if $\mu=4$, even the least crowded long run
has pair counts reaching $N^{1/2+o(1)}$ along a subsequence.

\begin{theorem}[Power growth]\label{growth}
For every irrational $\alpha$, with $2/\infty=0$,
\[
 \limsup_{N\to\infty}\frac{\log(1+R_N^-)}{\log N}
 =\limsup_{N\to\infty}\frac{\log(1+R_N^+)}{\log N}
 =(k-1)\left(1-\frac{2}{\mu(\alpha)}\right).
\]
Here one may take the extrema over all subsets of size at least
$\delta N$. The same formula holds with the primes replaced by any
strictly increasing positive integers $b_n=n^{1+o(1)}$.
\end{theorem}

\begin{proof}
Put $P=b_N$ and let $D$ count the integers $1\le d\le P$ with
$\|d\alpha\|_{\TT}\le s/(\delta N)$. Every point has at most
$2D$ neighbors, so $R_N^+\le(2D)^{k-1}$. Suppose $D\ge N^\tau$
infinitely often for some $0<\tau<1$. The strip
$|d|\le P$, $|d\alpha-a|\le s/(\delta N)$ has area $N^{o(1)}$.
By the triangle argument for \eqref{paral}, all its lattice
points then lie on a line for large such $N$. The primitive
direction $(q,a)$ with $q>0$ satisfies
\[
 q\le P/D\le N^{1-\tau+o(1)},\qquad
 |q\alpha-a|\le s/(\delta ND).
\]
These denominators tend to infinity since $\alpha$ is irrational.
Thus $\mu(\alpha)\ge1+(1+\tau)/(1-\tau)=2/(1-\tau)$.
Taking the supremum over attainable $\tau$ proves the upper
bound, including the trivial endpoint $\mu=\infty$.

For the lower bound take $2<\nu<\mu(\alpha)$ and use the
approximations in the definition. Choose $1<\gamma<\nu/2$ and
$N=\lfloor q^\gamma\rfloor$. Then $NP|\alpha-a/q|=o(1)$.
In every retained set the residue class argument in the preceding
proof gives $R_N^-\gg_{k,\delta}(N/q)^{k-1}$. Let $\gamma$
approach $\nu/2$ and then let $\nu$ increase to $\mu(\alpha)$.
For $\mu=2$ nonnegativity suffices.
\end{proof}

By the exact-exponent theorem of G\"uting, following Jarn\'ik
and Besicovitch (see \cite[p.~2]{BRS}), the set of irrational
multipliers in $[0,1]$ for which this common exponent equals
$(k-1)t$ has Hausdorff dimension $1-t$ for $0\le t\le1$.
At $t=1$ use the upper bounds for all finite exponents and the
existence of Liouville numbers. The power law alone gives no
boundedness conclusion when $\mu=2$.

\section{What can we prove for the golden ratio?}\label{sec:gold}

The exceptional set in an almost-everywhere theorem can contain
every quadratic irrational. We now work with one specified number
throughout. Assume for some $c>0$ and $0\le\beta<1$ that
\begin{equation}\label{dio}
          n\|n\alpha\|_{\TT}\ge c(\log(2n))^{-\beta}
                    \qquad(n\ge1).
\end{equation}
The case $\beta=0$ is bad approximability. For
$\alpha=(\sqrt5-1)/2$ we can take $c=1/3$ and $\beta=0$.
Indeed for the nearest integer $b$ to $n\alpha$, the product
$(n\alpha-b)(n\alpha'-b)=b^2+nb-n^2$ is a nonzero integer,
where $\alpha'=(-1-\sqrt5)/2$, and $|n\alpha'-b|\le3n$.
Adding one to $\alpha$ gives the same points on the circle.

\begin{theorem}[A bound at every large sample size]\label{bad}
Under \eqref{dio}, for each fixed $s>0$,
\[
               \limsup_{N\to\infty} R_N^+
                          \ll_{k,\delta} s^{k-1}.
\]
The maximum may include arbitrary subsets of size at least
$\delta N$. The implied constant is independent of $s$ and
$\alpha$. The onset of the bound may depend on both.
\end{theorem}

This gives the power of the window width predicted by Hauke's
conjecture \cite[p.~4]{Hauke}. It does not determine the leading
constant. We give a quantitative calculation for the predicted
pair count below. Hauke already explains the averaging of the
local factors for badly approximable rotations
\cite[Theorem 3 and pp.~5--6]{Hauke}. We include a short lattice
argument to give an error term and to allow the loss in
\eqref{dio}.

\subsection{Counting the available differences}

Write $Q=p_N$, $Y=Q/N\sim\log Q$ and
$E=(Y(\log(2Q))^\beta)^{1/2}$. For $m\ge1$, $0\le x\le1$ and
fixed $u>0$, let $D_m(x,u)$ count positive multiples $d$ of $m$
up to $xQ$ with $\|d\alpha\|_{\TT}\le u/N$. We claim that
\begin{equation}\label{stripcount}
           D_m(x,u)=2uxY/m+O_{c,u}(E)
\end{equation}
uniformly in $x,m$ for large $N$.

Consider the lattice $(mj/Q,N(mj\alpha-b))$, $j,b\in\ZZ$.
Its fundamental area is $v=m/Y$. Its shortest nonzero length
$\lambda$ satisfies $1/\lambda\ll_c E$. Indeed if
$0<|mj|\le Q$, the absolute product of the two coordinates
is at least $c/(Y(\log(2Q))^\beta)$, and the remaining
nonzero vectors have length at least one.

For clarity, count in the rectangle $(0,x]\times[-u,u]$
along lines parallel to a shortest vector. This vector is
primitive in the lattice. Complete it to a basis and reduce
the parallel component of the second vector to at most
$\lambda/2$ in absolute value. The lines are spaced by
$h=v/\lambda\ge\sqrt3\lambda/2$. On each of $O_u(1+1/h)$
lines the count is the length of the section divided by
$\lambda$, up to $O(1)$. The section length as a function
of transverse position has variation $O_u(1)$, since it
increases and then decreases, allowing jumps at the ends.
Its sum on the grid of spacing $h$ differs from the integral
divided by $h$ by $O_u(1)$. The resulting count is area
divided by $v$, with error $O_u(1+1/\lambda)$. For $N>2u$
there is at most one $b$ per $j$. This proves \eqref{stripcount}.

\begin{proof}[Proof of Theorem~\ref{bad}]
Take $u=2s/\delta$. Let $\mathcal D$ be the differences counted
by $D_1(1,u)$, put $r=\binom k2$ and
$S=\sum_{d\in\mathcal D} F_0(d)^r$. The comparison in
\eqref{compareblock} gives
\[
 R_N^+\ll_{k,\delta}Y^{1-k}|\mathcal D|^{k-2}S
                          \le C_{k,\delta}(S/Y)^{k-1},
\]
with zero count for the empty set. Indeed we may count all
prime tuples up to $Q$ and divide by $\delta N$.
All pair differences are in $\mathcal D$ in absolute value.

Truncate the product defining $F_0(d)^r$ at $z=(\log Q)^2$.
The omitted factors multiply to $1+O_k(1/\log Q)$ uniformly,
since $d\le Q$ has at most $\log Q/\log 2$ prime factors.
Expand the truncated product as $\sum_{m\mid d}c_m$. Here
$c_m$ is supported on squarefree products of primes at most $z$,
is multiplicative, and $0\le c_p\ll_k1/p$. Thus
$\sum c_m/m\ll_k1$ and $\sum c_m\ll_k(\log\log Q)^{O_k(1)}$
by Mertens' bound. By \eqref{stripcount},
\[
 S\le C_k uY+O_{k,c,u}\big(E(\log\log Q)^{O_k(1)}\big).
\]
The error is $o(Y)$ for fixed $\beta<1$. Divide by $Y$ and
take the upper limit before varying $s$.
\end{proof}

\subsection{The prime pairs still to be counted}

Let $\mathcal H=\{1\le d\le Q:\|d\alpha\|_{\TT}\le s/N\}$.
For each shift let $A_Q(d)$ count primes $p\le Q-d$ for which
$p+d$ is prime. The local prediction for this count is
\[
 M_Q(d)=\frac{Q-d}{(\log Q)^2}\,\mathfrak S_2(d),\qquad
 \mathfrak S_2(d)=
 2C_2\ind_{2\mid d}\prod_{\substack{p\mid d\\p>2}}\frac{p-1}{p-2},
 \qquad C_2=\prod_{p>2}\left(1-\frac1{(p-1)^2}\right).
\]
The factor at $p$ counts the fraction of residues avoiding
$0,-d$, divided by $(1-1/p)^2$. This definition makes no
assumption on the distribution of prime pairs.

\begin{proposition}\label{target}
Under \eqref{dio}, uniformly for $0\le x\le1$,
\[
 \sum_{\substack{d\in\mathcal H\\d\le xQ}}\mathfrak S_2(d)
     =2sxY+O_{c,s}(E\log\log Q).
\]
Consequently,
\begin{equation}\label{remain}
 R_{2,N}(s;\alpha)=2s+
 \frac2N\sum_{d\in\mathcal H}\big(A_Q(d)-M_Q(d)\big)
       +O_{c,s}\big(E\log\log Q/Y\big).
\end{equation}
\end{proposition}

\begin{proof}
With the same cutoff $z$, expand the odd factors as a divisor
sum with coefficients $b_m$ supported on odd squarefree products
of primes up to $z$, with $b_p=1/(p-2)$ there. The error in the
product is relatively $O(1/\log Q)$ on even shifts. The truncated
sum is exactly $2C_2\sum_m b_m D_{2m}(x,s)$.
Here $\sum b_m\ll\log z$ by Mertens' bound, and
\[
 C_2\sum_m b_m/m
 = C_2\prod_{2<p\le z}\left(1+\frac1{p(p-2)}\right)
 =1+O(1/z).
\]
Apply \eqref{stripcount} to obtain the asserted estimate.
Integrating in $x$ inserts the weight $1-d/Q$ and gives
$sY+O_{c,s}(E\log\log Q)$. Since
$Y/\log Q=1+O(1/\log Q)$ and both orders of every prime pair
occur, \eqref{remain} follows.
\end{proof}

For example, take the golden ratio, $N=100$ and $s=1$.
Then $Q=541$. Testing the integers from 1 to 541 gives
\[
\begin{array}{c|rrrrrrrrrr}
 d &55&89&144&233&288&322&377&432&466&521\\ \hline
 A_Q(d)&0&0&35&0&20&12&1&11&3&1
\end{array}
\]
Thus 83 unordered pairs contribute and $R_{2,100}=1.66$.
An odd difference can occur only with one prime equal to two.

For the golden ratio the error outside the sum in \eqref{remain}
is $O_s(\log\log Q/\sqrt{\log Q})$. There is also a direct way
to generate exactly the shifts in that sum. Let $f_0=0,f_1=1$
and $f_{j+1}=f_j+f_{j-1}$ denote Fibonacci numbers in this
paragraph only. Choose $f_j\le\sqrt{QN}<f_{j+1}$. Then use
\[
 d=uf_j+vf_{j+1},\qquad
 0<d\le Q,\qquad |u\alpha^j-v\alpha^{j+1}|\le s/N .
\]
Indeed the columns $(f_j,f_{j-1})$ and $(f_{j+1},f_j)$ have
determinant $\pm1$, and $f_j\alpha-f_{j-1}=(-1)^{j-1}\alpha^j$.
Thus each shift occurs once for large $N$. The two inequalities
give $|u|+|v|\ll_s\sqrt Y$ by inversion, since
$f_j\asymp\sqrt{QN}$ and $\alpha^j\asymp1/f_j$.
Only $2sY+O_s(\sqrt Y)$ shifts occur by \eqref{stripcount}.
To obtain the pair law one still needs the signed sum in
\eqref{remain} to be $o(N)$ for every fixed $s$.
A bound for most shifts among all integers up to $Q$ need not
control these particular shifts. For example, Cauchy--Schwarz
on this set would suffice if the sum of the squared errors there
were $o(N^2/Y)$. Applying that test to all shifts would impose a
much stronger condition.

\subsection{Lower bounds for the number of neighbors}\label{sec:bound}

\begin{theorem}\label{explicit}
Under \eqref{dio}, for each fixed $s>0$, the limit inferior of
$R_{2,N}(s;\alpha)$ is at least $Bs-A/2$ for each column below.
\[
\begin{array}{c|ccccc}
 A&1&1.01&1.5&3&4\\
 B&1.1303&1.1374&1.2040&1.2501&1.2528
\end{array}
\]
\end{theorem}

At half the mean spacing the first column gives $0.06515$.
At ten mean spacings the fourth gives $11.001$. The predictions
are one and twenty. We use one divisor sum to reduce the cost of
counting a point against itself and a second to pay for any excess
weight, even inside the target interval.

\paragraph{Estimates for a single shift.}
Put $L=\log Q$, $P(n)=\ind_{n\text{ prime}}$ and write
$[A,B]_h=\sum_{1\le n\le Q-h} A(n)B(n+h)$.
For smooth real $f$ on $[0,\infty)$ supported in $[0,a]$ with
$f'(0)=-1$, set
\[
 T_f(n)=\sum_{d\mid n}\mu(d)f(\log d/L),\qquad
 J_f=\int_0^\infty f'(u)^2\,du.
\]
If $a<1/2$ then
\begin{align}
 {}[P,T_f]_0&=(f(0)+o(1))N, &
 [T_f,T_f]_0&=(J_f+o(1))N.\label{diagsieve}
\end{align}
For $1\le h<Q$ each of $[P,T_f]_h,[T_f,P]_h,[T_f,T_f]_h$ equals
$M_Q(h)+o(Q/L^2)$. For another such function $g$ supported in
$[0,b]$, $b<1/4$, we also have
\begin{equation}\label{pairsieve}
 {}[P,T_g^2]_h=J_g M_Q(h)+o(Q/L^2).
\end{equation}
All errors are uniform in the shift for fixed functions.
These estimates follow the method of Goldston and Y\i ld\i r\i m
\cite{GY}. Their Theorem~1.4 restricts the shifts, so we give the
details for the full range.

The first assertion of \eqref{diagsieve} follows from $T_f(p)=f(0)$
for $p>Q^a$. In the two-divisor sum $[T_f,T_f]_h$ the Chinese
remainder theorem gives density $\ind_{(d,e)\mid h}/[d,e]$
times $Q-h$, with total rounding error $O_f(Q^{2a})$.
Here $[d,e]$ denotes the least common multiple.

In the sums with a prime, the modulus $q$ is $d$ or $[d,e]$.
The prime lies in the class $-h$ up to $Q-h$, or in the class $h$
on $(h,Q]$ for the reverse order. A non-reduced class costs at
most $O(L)$ primes per divisor tuple, since each divides $q$.
For reduced classes replace the count by the integral of $1/\log t$
over the interval above 2, divided by $\varphi(q)$.
Indeed for fixed $c<1/2$ the maximal Bombieri--Vinogradov theorem
\cite[pp.~1--3]{BV} gives $\sum_{q\le Q^c} E(q)\ll_A QL^{-A}$
for every $A$, with $E(q)$ the largest absolute error up to any
endpoint at most $Q$ in any reduced class. Removing prime powers
and using partial summation costs at most $O(Q^{1/2+c}L^2)$
in addition. Take $c=a$ or $2b$. Each squarefree $q$ occurs at
most $3^{\omega(q)}$ times. Cauchy--Schwarz absorbs this factor
since $E(q)\ll Q2^{\omega(q)}/q$ and
$\prod_{p\le Q}(1+18/p)\ll L^{18}$.

To evaluate the densities, write
$f(t)=\int_{\RR}\widehat F(u)e^{-(1+iu)t}\,du$ for $t\ge0$
by smoothly extending $e^tf(t)$ with compact support. Do the
same for $g$. Write $z=(1+iu)/L$, $w=(1+iv)/L$,
$A=p^{-z}, B=p^{-w}$ and $Z(z)=\zeta(1+z)$.
The following table gives the Euler factors after inversion and
the products extracted from them. In the first, second and last
rows $h>0$.
\[
\begin{array}{c|c|c}
 &\text{local factor}&\text{product extracted}\\ \hline
 [T_f,T_f]_h&1-(A+B)/p+\ind_{p\mid h}AB/p&1/(Z(z)Z(w))\\
 {}[P,T_f]_h&1-\ind_{p\nmid h}A/(p-1)&1/Z(z)\\
 {}[T_f,T_f]_0&1-(A+B-AB)/p&Z(z+w)/(Z(z)Z(w))\\
 {}[P,T_g^2]_h&1-\ind_{p\nmid h}(A+B-AB)/(p-1)&Z(z+w)/(Z(z)Z(w))
\end{array}
\]
The products converge absolutely before taking limits. At zero
the remaining product is 1 in the diagonal row and $\SSS_2(h)$
otherwise. The ordinary remaining factors are $1+O(p^{-2})$
with derivatives $O(p^{-2}\log p)$. At primes dividing a nonzero
$h$, replace $p^{-2}$ by $p^{-1}$ in both bounds.
Splitting at $p=L$ and using $\sum_{p\mid h}\log p\le L$,
the product of the upper bounds is $(\log L)^{O(1)}$.
On $|u|,|v|\le\sqrt L$, telescoping therefore gives absolute error
$O(L^{-1/2}(\log L)^{O(1)})$ on setting the remaining factors
to their values at zero. This also covers the zero factor at 2
for odd $h$. Outside the box rapid Fourier decay beats the
absolute product bound $Z(1/L)^{O(1)}$.

The leading terms of the extracted products are $zw$, $z$ and
$zw/(z+w)$, with relative errors $O(L^{-1/2})$ in the box.
Inversion gives $1/L^2$, $1/L$ and $J_f/L$ (or $J_g/L$),
respectively, using $-f'(0)=1$ and
$1/(z+w)=L\int_0^\infty e^{-L(z+w)t}\,dt$.
After multiplication by $L^2$ or $L$ the leading terms grow only
polynomially in the frequencies. The errors are thus little-oh
on these scales even after the logarithmic factors above.
Finally the prime integral is $(Q-h)/L+O(Q/L^2)$ uniformly.
This proves all the estimates.

\paragraph{Restricting the prime range.}
We will need the same estimates on subintervals. For a signed shift
$d$ with $0<|d|\le Q$, restrict $n/Q$ and $(n+d)/Q$ to intervals
$I,J\subset[0,1]$. Replace $Q-|d|$ in $M_Q(|d|)$ by
$Q|I\cap(J-d/Q)|$ and on the diagonal replace $N$ by
$N|I\cap J|$. All errors above are unchanged in \emph{absolute}
size, uniformly even for moving endpoints. Indeed the allowed
integers form one interval. Rounding still costs $O(1)$ per divisor
tuple, and an interval of primes uses two endpoints in the maximal
estimate. On the diagonal use the same uniform prime integral and
the prime number theorem with error $o(N)$, also uniform by
splitting off $[1,\eps Q]$. We never divide by the overlap length.

In the mixed terms the $O(Q/L^2)$ error in the prime integral
is multiplied by $O((\log L)^{O(1)}/L)$, hence is harmless.
For negative shifts interchange the two intervals and factors.

For later use write $g_f=-f'$ and allow arbitrary $g_f(0)$.
The same inversion gives factors $g_f(0)$ for $P,T_f$ and
$g_f(0)g_k(0)$ for $T_f,T_k$ off the diagonal, since inversion of
$z$ gives $g_f(0)/L$. On the diagonal the constants are
$f(0)=\int g_f$ and $\int g_fg_k$ by polarization. Thus for
$C_i=c_iP+T_{f_i}$ with fixed real coefficients and functions
supported in a common $[0,a]$, the predicted off-diagonal factor
is $u_i u_j$, where $u_i=c_i+g_{f_i}(0)$, if the prime pair itself
is replaced by its prediction. The actual diagonal factor is
\begin{equation}\label{diagblock}
 D_{ij}=(1-a)c_ic_j+\int_0^a(c_i+g_{f_i})(c_j+g_{f_j}).
\end{equation}
Only a fixed number of intervals and functions is used.

\begin{proof}[Proof of Theorem~\ref{explicit}]
Let $H$ be a nonzero real step function of bounded support. Set
\[
 K(z)=A\frac{\int H(v)H(v+z)\,dv}{\int H^2},\qquad
 B_K=\int_{\RR} K-4\int_{\RR}(K-\ind_{[-1,1]})_+ .
\]
We claim the bound $sB_K-A/2$. Write $t=N(d\alpha-b)$ and sum
over $0<|d|\le Q$, $b\in\ZZ$, counting both signs. For bounded
$t$ there is at most one $b$ per $d$ for large $N$. By
Proposition~\ref{target} and symmetry, the sum of
$M_Q(|d|)V(t)/N$ tends to $\int V$ for compactly supported
piecewise continuous $V$.

The periodized kernel $\sum_b K(t/s)$ on differences $d$ is
positive semidefinite, being the normalized inner product of
translates of $H(\cdot/s)$ on a circle of length $N$, scaled by
$A$. Apply it to $P-T_f$ with $g_f(0)=1$. On opening the square,
the two mixed terms and the divisor term combine to give
$-M_Q(|d|)$ up to $o(Q/L^2)$ per shift. Only $O_s(L)$ shifts
occur. After division by $N$ the diagonal tends to
$A(1-2f(0)+J_f)$. Take $g_f$ smooth between zero and one, equal
to one up to $a-\eps$ and zero from $a$ onwards. After the limit
in $N$, let $\eps\downarrow0$ and $a\uparrow1/2$. We obtain
\[
 \liminf_N\frac1N\sum_{d,b} A_Q(|d|)K(t/s)
             \ge s\int K-A/2 .
\]
To pass to the box, subtract only the positive excess. For any
nonnegative compactly supported piecewise continuous $V$,
\[
 \limsup_N\frac1N\sum_{d,b} A_Q(|d|)V(t)\le4\int V.
\]
Indeed $P(n)\le T_g(n)^2/g(0)^2+\ind_{n\le Q^{b_0}}$ for
$g(0)>0$ and support in $[0,b_0]$, $b_0<1/4$.
The correction costs $O_V(Q^{b_0}L)$ before normalization.
Use $A_Q(|d|)$ for both signs, apply \eqref{pairsieve} and smooth the ramp as above, giving
$J_g/g(0)^2\to 1/b_0$, then take $b_0\uparrow1/4$.
Using $V(t)=(K(t/s)-\ind_{[-s,s]}(t))_+$ proves the claim.

\emph{Checking the constants.} The accompanying file
\texttt{check\_dual.py} supplies the five integer lists $v$
in column order. Use their entries as successive heights of $H$
on cells of width $1/n$, with zero elsewhere. Here are checksums
and strict lower bounds, all computed with rational numbers.
\[
\begin{array}{c|r|r|r|c}
 A&n&\sum v_i&\sum v_i^2&B_K\text{ exceeds}\\ \hline
 1&40&79737&125326255&1.130310\\
 1.01&40&79379&124354085&1.137474\\
 1.5&60&82788&121835074&1.204032\\
 3&60&615331&12483560497&1.250141\\
 4&60&447804&8601167188&1.252848
\end{array}
\]
For reproduction put $c_j=\sum_i v_i v_{i+j}$. Then $K(j/n)=Ac_j/c_0$
with linear interpolation (the overlap of two cells is triangular), and $\int K=A(\sum v_i)^2/(nc_0)$.
Subtract the constant box value on each open cell. If the resulting
endpoint values in increasing order are $l,r$, the mean positive
part is zero for $r\le0$, $(l+r)/2$ for $l\ge0$, and
$r^2/(2(r-l))$ otherwise. Sum over nonnegative cells and multiply
by $2/n$. This accounts for every crossing, including those near zero.
\end{proof}

\subsection{Sliding a window past a fixed rotation}

Place a window of width $T/N$ at a uniformly chosen point $U$ on
the circle. Its count has mean $T$ when $N>T$. How much must it
fluctuate? The comparison with divisor sums has precedents for
primes in short intervals on the line \cite{Goldston,WalkerSieve}.
Here the relevant differences are scattered throughout $[-Q,Q]$.

\begin{theorem}\label{windowvar}
Under \eqref{dio}, the count has variance with limit inferior at
least $T/2$ for every fixed $T>0$. More generally, let $F$ be
a fixed real linear combination of indicators of bounded rectangles
in $[0,1]\times\RR$. Then
\[
 X_F=\sum_{p\le Q}\sum_{b\in\ZZ}F(p/Q,N(p\alpha-U-b)),
 \qquad \liminf_N\operatorname{Var}_U X_F\ge\tfrac12\int F^2.
\]
In particular, one may subtract counts in two windows or restrict
the primes in each window to a different interval.
\end{theorem}

\begin{proof}
We record a two-dimensional form of Proposition~\ref{target}.
With $x=d/Q$, $t=N(d\alpha-b)$ and the same signed sum as before,
\begin{equation}\label{jointlimit}
 \frac1Y\sum_{d,b}\SSS_2(d)W(x,t)\longrightarrow
                 \int_{[-1,1]\times\RR}W(x,t)\,dx\,dt
\end{equation}
for compactly supported Riemann integrable $W$, writing
$\SSS_2(d)=\SSS_2(|d|)$. The shortest-vector proof of
\eqref{stripcount} applies to translated rectangles with the same
error, with at most one point to remove at $d=0$. Expand the
local factors as before. The error after division by $Y$ is
$O(E\log L/Y)=o(1)$ for fixed rectangles. Positivity gives the
claim by upper and lower sums.

Let $Y_F$ replace the prime sum in $X_F$ by the sum over
$1\le n\le Q$ with weights $T_f(n)$, where $g_f(0)=1$.
Write $m_F=\int F$ and $e_F=\int F^2$. The prime number theorem
gives $\EE X_F\to m_F$. Both $\EE X_FY_F$ and $\EE Y_F^2$ have
off-diagonal part tending to $m_F^2$. Indeed, for two rectangles
$I\times B,J\times C$ the average overlap for shift $d$ is the sum
over $b$ of $|B\cap(C-t)|/N$, subject to the two prime-range
restrictions. The interval estimates above and \eqref{jointlimit}
therefore give the limit
\[
 \int |I\cap(J-x)|\,dx\int |B\cap(C-t)|\,dt=|I||J||B||C|,
\]
since the prefactor is $QY/(NL^2)\to1$. The uniform errors sum
to $o(1)$ after normalization. The diagonal limits are $f(0)e_F$
and $J_fe_F$. Expand $\EE(X_F-Y_F)^2\ge0$, subtract the squared
mean of $X_F$, and use the same ramps as in Theorem~\ref{explicit}.
\end{proof}

For a single interval let $Z_T=X_F-Y_F$ with $F=\ind_{[0,1]\times[0,T]}$.
The overlap is $(T-|t|)_+$. Its normalized sum against $A_Q$
is exactly $\int_0^T R_{2,N}(s;\alpha)\,ds$ by integration of each
pair indicator. Against $M_Q$ the sum tends to $T^2$ by
\eqref{jointlimit}. Thus
\[
 \EE Z_T^2-T(1-2f(0)+J_f)
   =\int_0^T\big(R_{2,N}(s;\alpha)-2s\big)\,ds+o(1).
\]
For any one fixed admissible $f$ with $g_f(0)=1$, convergence of
the left side to zero at all positive rational $T$ is equivalent
to the pair law. Indeed averages over short intervals with rational
endpoints on either side squeeze the nondecreasing count at $s$.
Conversely convergence of the counts gives a uniform bound on
each compact interval by monotonicity. The argument above only
used nonnegativity of the square.

\section{What the second moments leave undecided}\label{limits}

Could more tests of the same kind settle the pair law? We give a
negative answer for a precise class of tests. We keep the prime
diagonal, the mixed sums and the divisor sums, but replace each
off-diagonal product $P(n)P(m)$ by a nonnegative real weight.
Such a table need not come from any set of points. In particular
we do not impose the joint identities between pairs sharing a prime.

\paragraph{The tests.}
Use a fixed partition of $[0,1]$ into intervals and finitely many
labels $i$. Label $i$ stands for $C_i=c_iP+T_{f_i}$ on one cell
$I_i$, and zero elsewhere. A cell may have several labels.
Let $K_{ij}(d,b)$ be a positive semidefinite kernel on labels and
integer positions in $\ZZ^2$. This means that for every finite
list $(i_r,z_r)$ the matrix
$(K_{i_r i_l}(z_l-z_r))_{r,l}$ is positive semidefinite.
Allow $K$ to vary with $N$, with bounded diagonal at zero and
support in $|N(d\alpha-b)|\le T$ for fixed $T$. The test is
\begin{equation}\label{gramtest}
 \frac1N\sum_{i,j}\sum_{\substack{1\le n,m\le Q\\
                 n/Q\in I_i,\ m/Q\in I_j}}\sum_b
 C_i(n) C_j(m) K_{ij}(m-n,b)\ \ge\ -o(1).
\end{equation}
For the actual products the left side is nonnegative. Repeat each
$n$ at positions $(n,l)$ for $1\le l\le H$ and divide the quadratic
form by $H$. Letting $H\to\infty$ at fixed $Q$ removes the factor
$(1-|b|/H)_+$. In a replacement table change only the off-diagonal
prime products after expansion. The diagonal and all mixed
terms stay unchanged. The error is uniform over kernels with
a common diagonal bound, for fixed $T$, cells, labels, functions
and $a<1/2$. We also require the upper bound
for nonnegative $V$ used in Theorem~\ref{explicit}. The squared
majorant enters only through that bound, not as a test label.

\begin{theorem}\label{common}
Under \eqref{dio} there is one symmetric table of nonnegative
weights, independent of the cutoff $Q$, satisfying all these
tests. For $0<s\le1/8$ its normalized ordered pair count tends
to $16s^2/3$. Thus the tests cannot imply a lower bound $cs$
with one $c>0$ for all sufficiently small fixed $s$.
\end{theorem}

\begin{proof}
Put $\lambda=1/8$, $D(t)=(1-|t|/\lambda)_+$ and
$r=\max(3,n,m)$. For $n\ne m$ use
\begin{equation}\label{fixedtable}
 B(n,m)=\frac{\SSS_2(m-n)}{\log^2 r}
 \left[1-D\left(\frac r{\log r}\|(m-n)\alpha\|_{\TT}\right)\right].
\end{equation}
The larger integer sets the scale. Extending the range of the
sum never alters an old entry.

\emph{Changing scale.} Put $x=n/Q$, $y=m/Q$, $v=\max(x,y)$.
Inside any test we may replace $\log r$ by $L$ in the denominator
and the argument of $D$ by $vt$, with total normalized error
$o(1)$. In fact $|K_{ij}(d,b)|\le\sqrt{K_{ii}(0,0)K_{jj}(0,0)}$.
For $r\ge\eps Q$ the replacements are uniform since $Y/L\to1$
and $D$ is even and continuous. By \eqref{jointlimit} the sum of
the singular series on $|t|\le T$ is $O_T(Y)$. Below $\sqrt Q$
there are at most $\sqrt Q$ starting integers per shift, costing
$O_T(Y\sqrt Q/N)=o(1)$. From $\sqrt Q$ to $\eps Q$ the cost is
$O_T(\eps)$ since $1/\log^2r\le4/L^2$. Let $\eps\downarrow0$.
Dropping the subtraction now gives the required upper bound
with constant one in place of four.

\emph{The unperturbed term.} First omit $D$. The interval
estimates reduce the off-diagonal part to the weights
$u_i u_j\SSS_2(m-n)/L^2$ at each allowed pair, with normalized
error $o(1)$. This uses only $O_T(L)$ shifts, bounded entries
and a fixed number of labels. The resulting contribution is
nonnegative up to $o(1)$. Indeed truncate at primes $L^2$ as
in Proposition~\ref{target}, at cost $o(1)$ by \eqref{jointlimit}.
Each term has positive coefficient $2C_2 b_k$ and restricts
$n,m$ to the same residue modulo $2k$. Restore $n=m$ in these
terms and apply positivity within each residue class, with
coefficients $u_i$. The extra diagonal costs at most
$O(Q\sum_k b_k/(NL^2))=o(1)$.

\emph{Paying for the subtraction.} On each cell define
\[
 w(x)^2=\sum_{i,j:\ x\in I_i\cap I_j}c_i c_j K_{ij}(0,0),
 \qquad w(x)\ge0.
\]
By \eqref{diagblock} the actual diagonal contributes at least
$\tfrac12\int_0^1w^2+o(1)$, since the integral term there is a
sum of nonnegative quadratic forms. Cauchy--Schwarz for the
kernel bounds the combined entry multiplying $D$ by $w(x)w(y)$
in absolute value. Thus the cost is at most
\[
 \int_{[0,1]^2} w(x)w(y)\int_{-T}^T D(vt)\,dt\,dx\,dy+o(1)
 \le\lambda\int_{[0,1]^2}\frac{w(x)w(y)}{\max(x,y)}\,dx\,dy+o(1).
\]
For the first inequality, fix $z=(m-n)/Q$ and sum over $x$ with
$y=x+z$. After division by $Q$ the Riemann sum has error $O_T(1/Q)$
by bounded variation on the fixed cells. Apply \eqref{jointlimit}
in $(z,t)$, with prefactor $Y^2/L^2\to1$. Although the values of
$w$ may vary with $N$, expanding in the fixed cell indicators
leaves only finitely many integrals with bounded coefficients.

For $p(x)=x^{-1/2}$ one has
$\int_0^1p(y)/\max(x,y)\,dy=4p(x)-2$ for $0<x\le1$.
Apply $2w(x)w(y)\le w(x)^2p(y)/p(x)+w(y)^2p(x)/p(y)$.
The cost is at most $4\lambda\int w^2+o(1)$, covered
by the diagonal. This proves \eqref{gramtest}.

Finally $v$ has density $2v$ on $[0,1]$ under $dx\,dy$.
The same integral calculation for the unweighted box gives
$\int_{-s}^s\int_0^1 2v^2|t|/\lambda\,dv\,dt=16s^2/3$
when $s\le\lambda$.
\end{proof}

\subsection{Can a rapidly changing phase detect the error?}

For the golden ratio, a phase in the Fibonacci coordinates
$(u,v)$ is exactly a phase in $(d,b)$, since the change of basis
has determinant $\pm1$. Theorem~\ref{common} already allows these
phases. For a simpler model that may vary with $Q$, we can say
exactly what the tests detect. Write $e(z)=\exp(2\pi iz)$ and
$\widehat h(\eta)=\int h(t)e(-\eta t)\,dt$.

\begin{proposition}\label{phase}
Take the golden ratio and omit the interval marks, so every
$I_i=[0,1]$. Let $h$ be real, even, continuous and compactly
supported, with $0\le1+h\le4$. Replace the count at each nonzero
shift by $M_Q(|d|)(1+h(t))$, taking $b$ nearest to $d\alpha$.
The tests \eqref{gramtest} hold if and only if
$\inf_\eta\widehat h(\eta)\ge-1/2$.
\end{proposition}

\begin{proof}
We first show, in the signed sum convention of \eqref{jointlimit},
\begin{equation}\label{phaseinf}
 \lim_{N\to\infty}\inf_{\theta,\psi}
 \frac1N\sum_{d,b} M_Q(|d|)h(t)e(\theta d+\psi b)
                  =\inf_\eta\widehat h(\eta).
\end{equation}
The sums are real. Taking $(\theta,\psi)=(-N\alpha\eta,N\eta)$
gives the upper bound by \eqref{jointlimit}. For the reverse,
use the expansion in Proposition~\ref{target}. By
\eqref{stripcount}, terms $k>K$ cost at most
$O_h(\sum_{k>K} b_k/k+(\log L)/\sqrt Y)$ uniformly in the phase,
using the full squarefree coefficients for the tail. Restoring
the origin costs $O_h(Y\log L/L^2)$.

For fixed $k$, the lattice $(d/Q,t)$ with $2k\mid d$ has area
$2k/Y$. It contains the $2k$ multiples of both Fibonacci basis
vectors displayed after \eqref{remain}, of length $O_k(Y^{-1/2})$
in these coordinates. Hence distinct dual points are separated
by $\gg_k\sqrt Y$, since a nonzero dual vector pairs to a nonzero
integer with at least one of them. Apply Poisson summation to
$(1-|x|)_+h(t)$ on this lattice. To justify it, first smooth
each factor by a compactly supported smooth approximate identity
of the form $\rho*\widetilde\rho$ with $\rho\ge0$, $\int\rho=1$
and $\widetilde\rho(x)=\rho(-x)$. The normalized error tends
uniformly to zero with the smoothing radius by the rectangle count.
The phase translates the dual lattice. Apart from a nearest point
all Fourier values sum absolutely to $o_k(1)$ uniformly in that
translate, by rapid decay and packing in annuli of width comparable
to $\sqrt Y$ for fixed smoothing. The nearest value is bounded
below by $\inf\widehat h$, which is nonpositive by the
Riemann--Lebesgue lemma, since the tent and smoothing factors
have transforms in $[0,1]$. Its coefficient is
$(Y/L)^2 C_2 b_k/k$. Let $N\to\infty$, remove smoothing, then
let $K\to\infty$. The coefficients sum in the limit to one.

The unperturbed contribution is nonnegative up to $o(1)$ by
the residue argument above. For the perturbation contract
$K_{ij}$ against $c_i c_j$ to obtain a scalar positive definite
kernel. By the Fourier representation of positive definite
sequences on $\ZZ^2$, it is an average of characters against a
positive measure of mass equal to the kernel value at zero.
Thus \eqref{phaseinf} and \eqref{diagblock} prove sufficiency.
For necessity take $P-T_f$ with the ramps above and kernel
$(1-|t|/T)_+e(-\eta t)$. First let $N\to\infty$ with $T$ and $f$
fixed, then take the ramp limits and finally let $T\to\infty$.
The resulting inequality is $1/2+\widehat h(\eta)\ge0$.
\end{proof}

For example $h(t)=-(1-2|t|)_+$ has Fourier minimum $-1/2$ by
its sign and integral. Its pair count tends to $2s^2$ for
$s\le1/2$. Neither this example nor \eqref{fixedtable} is a
counterexample to Hauke's conjecture. Both describe information
lost when the prime products are replaced by pair weights.

\end{document}